\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref,enumitem,array}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}\newtheorem{problem}{Problem}
\theoremstyle{definition}
\title{Orthomodular Posets and Orthoalgebras: Partial Equations, States, and Faithful Representation}
\author{Joaquim Reizi Higuchi\\[3pt]\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\\small ORCID: \href{https://orcid.org/0009-0006-1392-3770}{0009-0006-1392-3770}}
\date{25 December 2026, 91-source v0.7.2; author approval copy}
\begin{document}\maketitle
\begin{abstract}
Orthomodular posets and orthoalgebras separate partial event addition from arbitrary lattice joins. This survey reconstructs the foundations of these structures, their morphisms and partial quotients, free and categorical constructions, decomposition models, state separation, topology and operator representation. It distinguishes scalar state feasibility, weak projection representation and order reflection, and reviews finite certificates and all-orders moment tests. Exact separator transport for fixed local algebras and the limitations of projection-profile comparison supply a structured account of local-to-global representation. We separate established literature, recent preprints and internally checked results, identify which representation questions remain open, and outline concrete proof obligations for future work. This is a working, not submission-ready, synthesis.
\end{abstract}
\medskip\tableofcontents

\section{Introduction: three representation questions}
\label{sec:intro}
A family of feasible sharp measurements can be algebraically rich and still fail to have a lattice of all events. That observation places orthomodular posets (OMPs) between the combinatorial description of experiments and the geometry of projection lattices. Three questions that are frequently combined deserve independent answers:
\begin{enumerate}[label=(\roman*)]
\item When do local Boolean descriptions define a partial event algebra at all?
\item When can such an algebra be represented by projections without creating unwanted identifications or orders?
\item When can one recover a total lattice structure, a state model, or a larger operator algebra without changing the relevant old information?
\end{enumerate}
The third item itself has multiple meanings. A representation in a Boolean algebra, an orthomodular lattice, a Hilbert projection lattice, an interval of effects, and an amalgamated family of operator algebras may preserve quite different structures. We use the weakest morphism only where expressly stated. In the following we regard the nontriviality of the source and target, the preservation of orthogonal addition, and the reflection of nonorders as separate requirements.

Birkhoff and von Neumann's paper of 1936 \cite{BvN} found the nondistributive geometry associated with quantum propositions. It identified the problem of reconciling propositions from compatible observation spaces. Mackey subsequently formulated quantum mechanics through probabilities of observables and states, giving an operational route to orthomodular posets; see the historical account in Harding--Wang \cite[Sec.~2]{HW}. The projection lattice contains operations on arbitrary pairs, but the operational sum of mutually exclusive outcomes requires substantially less. Gleason's 1957 theorem \cite{Gleason} shows the strength of the full projection space as an event model: on a separable real or complex Hilbert space of dimension at least three, countably additive normalized positive measures on its closed subspaces come from positive trace-class operators of trace one. Finite-dimensional projection spaces have no such distinction between finite and countable additivity, but finite subdiagrams pose extension problems not answered by that theorem.
Greechie diagrams \cite{Greechie} made block-by-block construction a practical method for nonclassical logics, including ones without states. The later orthoalgebra formalism and effect algebras \cite{FB,FPtensor} refined the algebra of partial summation, which is not necessarily the algebra of all orthogonal joins. More recently, reconstruction of the event algebra from the order of its Boolean contexts \cite{HHLN,HN} and reduced order structures \cite{HJL26} has brought categorical and combinatorial approaches together.

The survey is organized around this change in viewpoint. Rather than tracing every branch of quantum logic, we pursue the algebraic chain from finite tests to actual orthoalgebras, states, universal projection relations, and exact transport between prescribed local models. We then distinguish these structural problems from the computational barriers identified by Slofstra and Fritz \cite{Slofstra,Fritz}. The recent research results discussed later include Higuchi's all-orders moment and tree/cycle gluing criteria, and internally verified follow-up results for width-two transport and projection-profile obstructions. The latter have not been established by journal refereeing. In particular, no claim is made that a finite graphical invariant deciding unrestricted Hilbert embeddability is known.

\subsection*{Scope map and algebraic taxonomy}
The survey covers fifteen standard algebraic topics and five distinct operational strands.
Partial operations have explicit definedness conditions; total-algebra notions cannot be imported by changing vocabulary.
\begin{center}\small
\begin{tabular}{p{.40\linewidth}p{.51\linewidth}}
\hline
Topic & Treatment \\\hline
1. Axioms and independence & Partial summation; assigned total expansions\\
2. Models and counterexamples & Greechie, decomposition, concrete and polar structures\\
3. Subobjects and embeddings & Preservation signatures; finite and Hilbert embeddings\\
4. Morphisms, congruences, quotients & Partial quotients and Boolean reflection\\
5. Free objects, generators, presentations & Kalmbach, monads, universal projection relations\\
6. Products, coproducts, pasting & Context diagrams, OA product, classical kernels\\
7. Centers and decomposition & Centrality, factor pairs, states and automorphisms\\
8. Representations & Set, orthogonality, vector, Hilbert and C*-models\\
9. Equations and quasi-equations & Definedness, implication, total expansions\\
10. Classification & Finite diagrams and graph criteria\\
11. Finiteness and completions & Cut criteria, orthocompleteness, finite generation\\
12. Computability and complexity & Certificates, moments, recognition boundaries\\
13. Duality and categories & Context reconstruction, monads, adjoints\\
14. Other algebraic structures & EA, partial Boolean, Baer *-semigroups\\
15. Open problems & Explicit research agenda and residual obligations\\\hline
States; probability; measurement; composition; quantum information & Five distinct sections with applications and limitations\\\hline
\end{tabular}
\end{center}
\begin{center}
\[
\boxed{\mathrm{OML}}\longrightarrow \boxed{\mathrm{OMP}}\longrightarrow
\boxed{\mathrm{OA}}\longrightarrow\boxed{\mathrm{EA}}.
\]
\small Each step forgets structure or weakens a condition: retain orthogonal
joins, forget triple coherence, then forget sharpness. Reverse arrows are not
general constructions. Partial Boolean algebra with transitive local order
is another description of OMP in the indicated category.
\end{center}
\section{Partial summation versus ambient order}
\label{sec:partial}
We begin with elementary but consequential distinctions that are often suppressed when one passes immediately to projection matrices.
\subsection{Basic structures and their morphisms}
An orthoposet has a bounded order and an order-reversing involution giving complementary bounds. A strong orthoposet also has a join for each orthogonal pair. In an OMP, orthogonal joins and the orthomodular law additionally ensure that
\[
x\le y\quad\Longrightarrow\quad y=x\mathbin{\oplus}(x'\wedge y),\qquad
x'\wedge y=(x\vee y')'.
\]
The displayed difference is determined by the order and complementation, not a new total operation. An OML is an OMP in which all two-element joins and meets exist.

The axioms for a nontrivial effect algebra are as follows. A partial sum is commutative on its domain; if $(a\oplus b)\oplus c$ exists then $a\oplus(b\oplus c)$ exists and coincides, with the intermediate sums defined; each $a$ has a unique $a'$ with $a\oplus a'=1$; and $a\oplus1$ is defined only for $a=0$. An orthoalgebra adds the implication $a\oplus a$ defined $\Rightarrow a=0$. The equality of the two possible domains of triple summation is obtained from commutativity and associativity. Binary orthogonality means summability in the OA. It agrees with $a\le b'$ in the induced order.
In this sense an OMP is an OA with the extra orthocoherence property that pairwise summable triples are jointly summable; a general OA need not have orthogonal joins as least upper bounds. An order $a\le b$ in an OA comes with its partial difference and hence with the three summands $a,b',b\ominus a$. We use the standard convention $b\ominus a$ when $a\le b$.

A map of effect algebras in this survey sends $1$ to $1$ and preserves all defined additions. It automatically preserves $0$ and complements: for each $a$, the equality $a\oplus a'=1$ gives $f(a')=f(a)'$, and $0'=1$. It preserves the induced order. A weak embedding is an injective such morphism. An order-reflecting embedding of an OA reflects summability: if $f(a)\oplus f(b)$ exists then $f(a)\le f(b)'=f(b')$, so $a\le b'$. Conversely, assuming the target and source OA structures, an additive map reflecting summability reflects the induced order, by applying the same test to $a,b'$. Addition-domain reflection therefore is an exact condition, not a demand to preserve arbitrary joins.

A strong lattice embedding, when both sides are OMLs, preserves both lattice operations as well as orthocomplementation and bounds, and is injective. It is order reflecting because $f(a)\le f(b)$ implies $f(a)=f(a)\wedge f(b)=f(a\wedge b)$, hence $a=a\wedge b$. One cannot infer the reverse implication in the comparison of methods: order reflection controls whether $a\wedge b=a$, not whether the greatest lower bound in the ambient algebra is the old element $f(a\wedge b)$. A lower bound in the target not in the image can lie strictly above the image of the source meet.

\begin{proposition}[Order reflection is not lattice preservation]
Take three distinct lines $A,B,C$ in the real plane, no two of them orthogonal, and add their three orthogonal complements. Their complement-paired ray lattice with $0,1$ is $MO_3$. Map it into $\mathcal P(\mathbb R^4)$ by sending the three ray labels to
\[
A\oplus A,\qquad B\oplus C,\qquad C\oplus C
\]
in the two orthogonal plane summands, and assign complement labels by orthogonal complements.
The resulting map is an order-reflecting weak embedding, but it need not preserve nonorthogonal meets.
\end{proposition}
\begin{proof}
Choose the three ray directions to be pairwise distinct and mutually nonorthogonal; their signed directions are then all distinct. Each of the six images has dimension two and each is distinct. The only pairs comparable in the source are those involving bounds or equality; distinct equal-rank planes cannot contain one another. Complements are as prescribed and every nontrivial orthogonal sum in the source is the sum of one label and its complement. Thus this is an order-reflecting morphism. The images of $B$ and $C$ have the common nonzero second summand $C$, whereas $B\wedge C=0$ in $MO_3$.
\end{proof}
This illustrates why the strong embedding problem and its complexity cannot be treated as merely a problem about order reflection.

\subsection{Three-valued comparison of semantic commitments}
For a relation $a\perp b$ and a proposed value $c$, the statement that $a\oplus b=c$ is logically stronger than an assertion of summability; it fixes a unique partial sum. In an effect interval, $a+b\le1$ characterizes the domain of addition. In a projection algebra, this condition for projections is equivalent to $ab=0$. Indeed $p+q\le I$ implies that for each unit vector $v$ in the range of $p$, $1+\langle qv,v\rangle\le1$, forcing $qv=0$ by positivity. The converse follows because orthogonal projections add to a projection. Thus a projection representation genuinely interprets the partial sum. A mere positive-effect interpretation may send distinct sharp elements to distinct unsharp effects, yet it cannot be upgraded to a projection interpretation by that observation alone.

One can define a relational signature with constants $0,1$, complement, and the ternary graph $R$ of summation. A partial identity need not agree with total equational logic: a formula that says if every subterm is defined then the final values are equal is different from a formula insisting on existence of a sum. To see this formally, take terms $s,t$ with occurrences of $\oplus$, let $\widehat s(\mathbf x,u)$, $\widehat t(\mathbf x,v)$ be existential conjunctions of the intermediate $R$-relations, and compare
\[
\forall\mathbf x,u,v\,
((\widehat s(\mathbf x,u)\land\widehat t(\mathbf x,v))\Rightarrow u=v)
\]
with $\forall\mathbf x\,\exists u,v(\widehat s\land\widehat t\land u=v)$.
They have different antecedent and consequent quantifiers. On a fixed finite source one can check either sentence by finite enumeration. This is not a reduction of either arbitrary semantic consequence problem to the total OML word problem.

\subsection{Linear triple systems: when blocks give a poset}
There is a direct small-scale model for the difference between OA, OMP and OML. Let $V$ be a finite set of atom names, each belonging to some triple in a family $\mathcal T\subseteq [V]^3$. Suppose each unordered pair of distinct names occurs in at most one triple. Form
\[
P(V,\mathcal T)=\{0,1\}\,\dot\cup\,V\,\dot\cup\,\{v':v\in V\}.
\]
The prime exchanges the two signed copies and the bounds. Define sums with $0$ in the usual way, $v\oplus v'=1$, and $a\oplus b=c'$ when $\{a,b,c\}\in\mathcal T$; do not define any other nonzero sums. The distinct labels are formal; no projection representation is presupposed.

\begin{proposition}[Triple-system criteria]
\label{prop:triples}
The displayed partial algebra is an OA. It is an OMP exactly when any three distinct names with all three pairs occurring in triples themselves constitute a single triple. Under that condition it is an OML exactly when any distinct atom names have at most one common neighbor in the adjacency graph of the triples.
\end{proposition}
\begin{proof}
Functionality follows from the pair hypothesis. The only associativity check with all entries nonzero occurs when a sum of two atoms is a coatom and the third entry must be its complementary atom. The complete sum is then the unit in the triple containing the pair. Conversely a complementary nonzero pair already sums to one and admits no further nonzero summand; no other associative case occurs. Commutativity, unique complements, and absence of nonzero self-sums follow immediately. The induced order has precisely the comparisons from $0,1$, equality, and $a\le b'$ for distinct atom names sharing a triple. In particular it is an orthoposet.

If three distinct atoms $a,b,c$ are pairwise summable, their triple sum exists exactly when $\{a,b,c\}$ belongs to $\mathcal T$. All other pairwise-summable triples either include zero, or contain a complementary pair, in which case the third entry must be zero. Thus the stated condition is precisely orthocoherence. Equivalently, for orthogonal atoms $a,b$, their sum is the coatom $c'$ of the unique triple containing them. An alternative coatom upper bound $d'$ would make $a,b,d$ pairwise adjacent; under the triple condition this forces $d=c$. Their sum is then the least upper bound in the induced order, and comparable pairs satisfy the OMP law as witnessed by the triple containing them.

Now assume it is an OMP. Distinct atoms have as proper upper bounds exactly the coatoms of their common neighbors. If there are none, their join is $1$; if there is one, its coatom is the join; if there are two distinct common neighbors, the two coatoms are incomparable and there is no least upper bound. Two distinct coatoms always have join $1$; an atom and a coatom have join that coatom when comparable and $1$ otherwise. Duality covers all meets. This proves the OML criterion.
\end{proof}
The proof is a direct specialization of the usual loop criteria in Boolean pasting; compare the historical construction in \cite{Greechie}. The special assumptions of three names per triple and pair uniqueness matter; ordinary hypergraph cycles do not provide a universal test for arbitrary Boolean overlap diagrams.

\paragraph{A triangular OA and an unavoidable additional order.}
Take the triples $\{a,b,c\}$, $\{a,d,e\}$ and $\{b,d,f\}$. Pair uniqueness holds. The atoms $a,b,d$ are pairwise summable but not jointly summable in the OA, so Proposition~\ref{prop:triples} gives a non-OMP. It nevertheless has a weak embedding into a Boolean algebra of subsets of four labels $\{1,2,3,4\}$: let
\[
a=\{1\},\ b=\{2\},\ d=\{3\},\quad
c=\{3,4\},\ e=\{2,4\},\ f=\{1,4\},
\]
and use complementary subsets for primes. All twelve proper signed sets are distinct, and the three required partitions hold. This model also yields an injective diagonal projection representation on $\mathbb R^4$.
But no projection representation of this OA can reflect its order: the three partition equations force $a,b,d$ to be mutually orthogonal, implying $P_d\le I-P_a-P_b=P_c$. In the source $d$ and $c$ are distinct atoms and incomparable. In particular weak embedding does not make the image an induced sub-OMP; it may generate a new summability relation, even if the source partial algebra is sharply interpreted.

\paragraph{A nonlattice OMP without triangular failure.}
Take a square cycle of four triples with distinct shared atoms $a,b,c,d$ in successive intersections and distinct private atoms, written
\[
\{a,b,x\},\quad \{b,c,y\},\quad \{c,d,z\},\quad \{d,a,w\}.
\]
Every adjacency triangle is one listed triple: the four shared atoms make a cycle without diagonals, and each private atom is adjacent only to the two names in its own block. Thus this diagram is an OMP. The atoms $a$ and $c$ have distinct common neighbors $b,d$, so $a\vee c$ is not defined. Finite OMPs can therefore fail to be lattices for a completely combinatorial reason. The converse distinction cannot be eliminated by replacing missing arbitrary joins by orthogonal joins.

\subsection{An orthoposet coreflection and its limitations}
Harding, Jen\v ca and Lindenhovius \cite[Theorem 3.2, Proposition 4.1, Theorems 5.4--5.5]{HJL26} give a new perspective on the relation between context and order. For a strong orthoposet $P$, define a new order on the same set by
\[
x\sqsubseteq y\quad\Longleftrightarrow\quad
x\le y\text{ and }x,y\text{ belong to one Boolean subalgebra of }P.
\]
They prove that $G(P)=(P,\sqsubseteq,{}',0,1)$ is an OMP and preserves exactly the Boolean subalgebras of $P$ (with their original Boolean operations). The construction is trivial on OMPs, but not on arbitrary ortholattices. Their Lemma 2.5 identifies the critical criterion for comparables:
\[
x\le y\text{ lies in one Boolean subalgebra}
\quad\Longleftrightarrow\quad
y=x\vee(x'\wedge y),\ 
x'=y'\vee(x'\wedge y).
\]
The two identities are both needed because the original order need not satisfy the orthomodular law.

For clarity, the proof mechanism for transitivity is as follows. Suppose $x\sqsubseteq y\sqsubseteq z$. The strong orthoposet hypothesis ensures every orthogonal binary join used next exists. Put $u=x'\wedge y$ and $v=y'\wedge z$. These are orthogonal and $u\vee v\le x'\wedge z$. Since $z=y\vee v=(x\vee u)\vee v=x\vee(u\vee v)$, one obtains $z\le x\vee(x'\wedge z)\le z$. Applying the same argument to $z'\sqsubseteq y'\sqsubseteq x'$ gives the second required identity. Hence $x\sqsubseteq z$. The Boolean pieces remain Boolean under the weaker order because their joins under $\le$ are still least upper bounds under $\sqsubseteq$ and all their internal comparisons survive. The full proof of equality of Boolean subalgebras includes the reverse direction, as given in Proposition~4.1 of the cited preprint.

Categorically, $G$ is a right adjoint to the inclusion of OMPs into strong orthoposets with order-, complement- and orthogonal-join-preserving morphisms. Its counit is the identity set map $G(P)\to P$; it need not be an order isomorphism. The same preprint proves that restriction of $G$ to ortholattices is right adjoint. This order-reduction theorem must not be read as an order-preserving completion of an arbitrary OA, a theorem of embedding into an OML, or a procedure that adds all missing joins. In particular its hypothesis is an existing strong orthoposet, not merely a test list, and its construction removes rather than adds ambient comparisons.

\subsection{Boolean context diagrams as reconstruction data}
Let $\operatorname{BSub}(P)$ order all Boolean subalgebras by inclusion. If $P$ is an OMP, every comparable pair $a\le b$ occurs together in the Boolean piece with (possibly zero) three atoms $a,b\ominus a,b'$. The original order is therefore the union of the orders internal to the Boolean contexts. Reconstructing the algebra from an unlabeled poset $\operatorname{BSub}(P)$ is a different matter: labels $a$ and $a'$ generate exactly the same basic four-element context.

Harding--Heunen--Lindenhovius--Navara \cite[Defs.~4.3 and 4.9, Thm.~4.16]{HHLN} solve that orientation ambiguity with directions. A basic element of the context poset is its bottom or an atom. An orthodomain is a directed-complete atomistic poset with compact atoms, principal ideals that are Boolean domains, and the exchange condition that distinct atoms covered by a common element have that element as their join. Near atoms whose join covers both determine a third atom below that join (an eight-element Boolean context has exactly three basic four-element subcontexts). A direction for a basic atom chooses principal pairs consistently over each larger Boolean context: restrictions through an inclusion are compatible and opposing choices over two height-two elements obey the additional covering condition of Definition~4.9. These are global consistency conditions, not independent signs on points of an arbitrary graph.

For a proper OA, directions recover the complementary labels and their partial addition. Proper excludes maximal Boolean contexts of four or fewer elements; the authors handle small maximal contexts separately rather than imposing the properness hypothesis without comment. Theorem 4.16 constructs the two directions corresponding to each complementary pair and recovers the OA operations from the exchange rules. The characterization in Theorem 5.16 of the same paper requires both sufficient directions and tallness. The hypergraph of height at most three in Theorem~6.4 then captures the relevant finite-dimensional context order; Theorem~6.8 shows that, for OMPs, the points and lines determine the hypergraph. A point here is a four-element Boolean context, not a ray or an atomic event of the OMP.

It is useful to compare this with the earlier Harding--Navara work \cite{HN} for OMLs: the lattice of subalgebras, and also the order of Boolean subalgebras, determines the OML up to isomorphism. The later OA reconstruction does not simply delete an arbitrary operation from that proof: for a general OA two Boolean subalgebras may have an intersection that is not Boolean, a phenomenon emphasized in \cite[Sec.~4]{HHLN}. Consequently the context order need not have binary meets. This is the reason the orthodomain axiom is local to its principal ideals, rather than an assertion of a globally Boolean domain.

For representation theory these results give the following rigorous distinction. Source reconstruction from context order can be solved even when projection realization of the reconstructed source fails. Conversely, a list of quantum-measurement contexts may have projection assignments even when it does not identify with the context order of any OA satisfying the prescribed distinctness labels. The input object must therefore be fixed first. In a finite problem the reconstruction theorem supplies a source-consistency gate; it does not supply the Hilbert-embedding gate.
\subsection{Logical exclusivity as a transitivity gate}
Abramsky and Barbosa \cite[Proposition 22]{AbrBarLogic} give a direct connection to partial Boolean algebras. Their local order is $a\le b$ iff $a,b$ are commeasurable and $a\wedge b=a$. Exclusivity of $a,b$ means there is $c$ with $a\le c$ and $b\le\neg c$; the logical exclusivity principle requires exclusive pairs to be commeasurable. If $a\le b\le c$, the exclusivity principle makes $a$ and $c$ commeasurable, so $a,b,c$ lie in a common Boolean subalgebra and transitivity follows. Conversely transitivity gives $a\le\neg b$ for any exclusive $a,b$ and hence commeasurability. The resulting transitive partial Boolean algebras identify with OMPs (Gudder's partial algebraic representation). The free extension of commeasurability and the reflection into the exclusive subclass in Abramsky--Barbosa do not by themselves guarantee an injective unit. Probabilistic exclusivity and extension of scalar states through that unit are distinct issues. This is a structural reason to treat arbitrary partial Boolean algebras separately from OMPs in contextuality theory.

\section{Constructing, enriching and completing event posets}
\label{sec:ompconstruct}

A partial algebra does not have a canonical total term operation replacing every undefined sum. One can instead enlarge the carrier, change the category of morphisms, or enrich the signature. These choices lead to three distinct constructions. The differences are important for deciding which construction might be used to preserve a finite quantum diagram.

\subsection{Kalmbach completion and monadic free objects}

Let $P$ be a bounded poset. The underlying set of its Kalmbach construction $K(P)$ is the collection of even finite chains, including the empty chain. Write a nonempty chain as
\[
 [x_1<x_2<\cdots<x_{2m}].
\]
The order is the interval containment order: each pair $[x_{2i-1},x_{2i}]$ must be contained in one pair of the target chain. The complementation is symmetric difference with $\{0,1\}$. The canonical map of bounded posets sends $x$ to $[0<x]$ when $x>0$ and to the empty chain otherwise. If $f$ is an isotone bound-preserving map, $K(f)$ sends an even chain to the set of those values occurring an odd number of times in its $f$-image. The parity deletion is essential: an isotone map need not map a strict chain to a strict chain.

In the category of bounded posets and bound-preserving isotone maps, this construction is left adjoint to the underlying-poset functor from OMPs. Jen\v ca's description of this adjunction and its monad is particularly instructive \cite[Secs.~3--4, Thm.~4]{JencaMonad}. The multiplication flattens an even chain of even chains by symmetric difference. The Eilenberg--Moore category of this monad is isomorphic to the category of effect algebras. For an effect algebra $E$, the monad algebra takes the chain above to the partial sum
\[
 (x_2\ominus x_1)\oplus\cdots\oplus(x_{2m}\ominus x_{2m-1}).
\]
The existence of this sum follows from the disjoint order-interval structure. Nested chain differences telescope, yielding the monad algebra multiplication equation. In the reverse construction, the structure map $m$ defines $b\ominus a=m([a<b])$ for $a<b$, and $a\ominus a=0$; the unit and multiplication axioms imply the difference-poset laws. Thus monadicity here is a way to organize partial operations, not a transfer of the Birkhoff variety theorem to every orthomodular structure.

A different base category gives another result. For bounded posets with an antitone involution, Jen\v ca \cite[Prop.~3.1, Thm.~3.1]{JencaOMPM} gives a characterization by isotone partial addition on orthogonal pairs and subtraction on comparable pairs, including cancellation, complement and the three-member orthogonality axiom. He proves that the forgetful functor from OMP to this base category is monadic. His proof uses the size bound on generated substructures to obtain the adjoint by the solution set condition; preservation/creation of the relevant split coequalizers then yields monadicity by Beck's theorem. The two theorems have different targets and different base categories: the first produces EA as algebras over bounded posets, whereas the second produces OMP over bounded involutive posets. Neither asserts that the universal carrier of an arbitrary OMP representation problem embeds in a Hilbert lattice.

\subsection{Interval orthogonality and MacNeille completion}

A third construction begins with the proper intervals of a bounded poset. Put
\[
 Q^+(P)=\{[x<y]:x<y\},\qquad
 [x<y]\perp[u<v]\quad\Longleftrightarrow\quad y\le u\ \text{or}\ v\le x.
\]
For a subset $S$ define $S^\perp$ by pointwise orthogonality and consider the complete ortholattice of fixed sets $S=S^{\perp\perp}$. The closure construction always supplies a complete ortholattice. Orthomodularity is a separate theorem. An orthogonality space is Dacey when every maximal pairwise orthogonal subset of a closed set generates that closed set under double orthogonal complementation. The Dacey criterion identifies precisely the orthomodularity of the associated logic.

Jen\v ca \cite[Thm.~4.10]{JencaIntervals} proves that, for a \emph{finite} bounded poset $P$, the following are equivalent: $P$ is a lattice; every orthoclosed set is of chain type (a finite union of principal interval ideals of separated endpoints); the interval orthogonality space is Dacey; its logic is an OML. In one direction lattice meet and join extend any overlapping maximal intervals to a larger closed interval, forcing separated endpoint chains. In the other direction a nonprincipal MacNeille lower cut with distinct maximal elements supplies an orthoclosed subset containing a maximal orthogonal singleton that does not generate it. The latter implication relies on finiteness, which supplies maximal witnesses. His Theorem~5.2 identifies the interval logic with $K(P)$ for a finite lattice. His Theorem~5.3 gives a complete lattice embedding of the MacNeille completion of \emph{any} bounded poset into the interval logic, using the map
\[
 \tau(I)=\{[x<y]:y\in I\}.
\]
This reflects order and arbitrary joins and meets of cuts. It does not give orthomodularity for all $P$, and it does not assert preservation of a preexisting event-poset orthocomplementation by $\tau$.

These distinctions clarify why one must not use completion as a black box in an OMP representation problem. A finite concrete embedding, a completed ortholattice, a complete OML and a complete Hilbert projection lattice are four different targets. Applying a left adjoint to a diagram often adds relations and can collapse old distinctions. Only the explicit preservation and reflection clauses of the relevant theorem determine whether the original diagram survives.

\subsection{Total set-valued implication and the finite-height boundary}

Chajda and L\"anger \cite[Def.~2.1, Prop.~2.2, Thms.~2.5--2.7]{ChajdaImp} define an implication in a finite-height OMP by
\[
 x\to y=\{y\vee u:u\in \max L(x',y')\},
 \qquad L(a,b)=\{z:z\le a,\ z\le b\}.
\]
The join in this formula exists because $u\le y'$. The output is a subset of the OMP and is everywhere defined, not necessarily a single element. For example, unequal maximal common lower bounds produce different values: cancellation of the common summand $y$ forces equality only when the lower bounds coincide. The order can be recovered through $x\le y$ if and only if the output is $\{1\}$, and $x\to 0=\{x'\}$. Orthogonal sums are recovered by orthogonal inputs to iterated implication. Their forward construction satisfies the implication-poset axioms, and the reverse construction recovers an OMP. The reverse-and-forward identity on arbitrary implication posets requires their additional condition (C), which identifies the output with the maximal-lower-bound prescription. Theorem~3.3 establishes algebraizability of the corresponding deductive system. This is a precise logical calculus for a particular semantics; it is not a decision procedure for strong Hilbert embeddability of finite tabulated OMPs.

Chajda, Kola\v r\'ik and L\"anger \cite[Thm.~3.1]{ChajdaGen} sharpen the finite nonlattice boundary: the least size of a nonlattice OMP is 18, and the minimizer is unique up to isomorphism. The key proof starts with two elements without a least upper bound and two distinct minimal upper bounds. Orthocomplementation adds the dual configuration, and orthomodular differences within the two upper bounds provide four additional distinct elements and their complements. The resulting 18-element order is forced at equality. In particular the four-block square in Proposition~\ref{prop:triples} realizes genuine OMP nonlattice behavior at the smallest possible cardinality. This does not follow from a small-model theorem for arbitrary equations; it is a cardinality argument using the structure of a particular missing join.

\subsection{Centrality, symmetric difference, and block enrichment}

The order-theoretic generalization of compatibility need not force a Boolean subalgebra. Chajda and L\"anger \cite[Prop.~6.3, Thm.~6.10]{DeltaBlocks} use an upper/lower-cone relation $\Delta$ approximating the OML distributive decomposition of one element relative to another. A $\Delta$-block is maximal among complement-closed sets whose pairs satisfy that relation. In an orthogonal poset such a block is an orthomodular subposet. For an OMP it is weakly Boolean, and the authors additionally require their maximality property to conclude that it is a Boolean subalgebra. They exhibit an OMP which is a $\Delta$-block of itself and yet is not a lattice. Thus replacing Boolean contexts by maximal pairwise compatibility in a generalized relation changes the reconstruction data.

Navara and Pt\'ak \cite[Def.~1, Thm.~4]{NavaraXOR} consider orthocomplemented difference posets (ODPs) enriched with an associative total symmetric difference $\triangle$, with $x\triangle1=1\triangle x=x'$ and $x,y\le z$ implying $x\triangle y\le z$. The structure is already orthomodular. An example is the collection of even-cardinality subsets of an even finite set, with ordinary set symmetric difference. They distinguish three increasingly weak conditions, involving disjointness implying orthogonality, selective maximal Frink ideals, and a weak Boolean separation law. The proof of the first implication extends a Frink ideal by $a'$ whenever $a$ is outside it, using a nonzero common lower bound of $a$ and the complement of a finite-set upper bound. The second implication uses a maximal selective ideal containing the principal ideal of $a'$. Under the strongest condition maximal selective ideals yield order-separating two-valued descriptions. This is compatible with arbitrarily many incompatible elements, so the extra operation and classical representation do not force a Boolean lattice.

For a counterexample without extra terminology, consider the even subsets of $\{1,\ldots,6\}$ with disjoint union. They form a concrete OMP with total symmetric difference. The intersection of two two-element subsets meeting at one point is not an event; it is therefore not legitimate to compute every meet as intersection. Nor does the fact that each pair admits a symmetric difference force them to be compatible within a Boolean context.

\subsection{Atomicity is not a completion theorem}

Tkadlec \cite[Thms.~3.2, 3.7, Exs.~3.4--3.6]{TkadlecAtom} distinguishes atomicity, atomisticity and orthoatomisticity in effect algebras. Atomicity means that every nonzero element dominates an atom. Atomisticity requires that each element be the supremum of the atoms below it; orthoatomisticity requires a sum of an orthogonal family of atoms. Under the disjunctivity condition that $a\not\le b$ has a nonzero $c\le a$ with $c\wedge b=0$, atomicity is equivalent to atomisticity. The proof selects an atom below such a $c$ to separate $a$ from $b$. For orthoatomisticity the paper establishes a different sufficient condition: weak orthocompleteness, Archimedeanness and atomicity. Select a maximal orthogonal family of atoms with finite partial sums below $a$. Any proper upper bound of its finite sums below $a$ would leave an additional atom in the remainder, so $a$ is a minimal upper bound; weak orthocompleteness makes it the supremum. In an OMP the Archimedean property is automatic, but weak orthocompleteness is not. The counterexamples distinguish the missing assumptions and are not simply failures of finite dimensionality. For a representation problem involving countably many events this warns against replacing preservation of arbitrary orthogonal sums by density of finite atomic sums without checking the existence of those suprema.

\subsection{Partial residuals and compatibility}
A different approach to partial order logic is to define a residuated operation only on the domain where the order supplies the corresponding meet or join. Chajda and L\"anger \cite[Theorems 9--11]{ChajdaConditional} use $a\cdot b=a\wedge b$ when $a'\le b$ and $a\to b=a'\vee b$ when $b\le a$. The hypotheses on the domains are indispensable. Their conditional adjunction, divisibility and orthogonality axioms recover the orthomodular poset and the two partial operations. This does not require finite height, in contrast to the multiple-valued operators considered earlier. Their equivalence is between structures with specified domains, not a signature of total meet and join.

The theory of compatibility needs separate care. In Chovanec's quasi-orthocomplemented poset formulation \cite[Theorem 3.6]{ChovCompat}, subject to the c-f-distributivity property, a family of Boolean subalgebras has a common Boolean container precisely when the union is finitely compatible. Finite compatibility permits a common refinement for each finite subfamily; their union generates the asserted common Boolean subalgebra. Pairwise compatibility of the Boolean subalgebras is weaker. In the even-subset logic of an eight-element set the paper exhibits three four-element Boolean subalgebras whose respective chosen generators have a singleton triple intersection, although each two generators belong to a common Boolean subalgebra. The relevant obstruction is simultaneous refinement, not failure of individual pairwise calculations.

\subsection{Maximal jointly compatible families}
Brabec \cite[Theorems 2--3]{BrabecCompat} proves that maximal finitely compatible families in an orthomodular poset are Boolean subalgebras, and if the poset is sigma-orthoadditive the blocks are sigma-complete. The proof extends orthogonal coverings under complementation and the finite sums involved in Boolean operations; Lemmas 5--8 establish closure under countable pairwise orthogonal joins in the sigma-orthoadditive setting. Importantly the OML principle of pairwise compatibility implying joint compatibility cannot in general be imported into OMPs. This supports the use of whole tests rather than a bare pairwise compatibility graph.

\subsection{A noncanonical total expansion}
Chajda, Kola\v{r}\'ik and L\"anger \cite[Theorems 3--5, Corollary 7]{LambdaPosets} characterize complementarity, orthogonality and (almost) skew-orthomodularity using total bounded lambda-lattices assigned to a bounded poset with unary operation. Write $\sqcup$ and $\sqcap$ for chosen upper and lower bounds, agreeing with actual joins and meets when they exist. For instance the condition
\[
 (((x\sqcap y')\sqcup z)\sqcup(y\sqcup z))\sqcap((x\sqcap y')\sqcup y)
 = (x\sqcap y')\sqcup y
\]
ensures the existence of orthogonal joins, provided complementarity has already been imposed. Indeed if $a\le b'$ and $a,b\le c$, substituting $x=a,y=b,z=c$ shows $a\sqcup b\le c$, making the chosen bound the least upper bound. Conversely the existence of orthogonal joins gives that inequality. The paper proves independence of its first four identities and that they do not imply the fifth, the skew orthomodular identity. Theorems 8--9 give an explicit Malcev term and congruence regularity for varieties with the stated identities. Because the assignment of other bounds is not canonical, these are congruences of total expansions, not automatically congruences of the original event structure. This supplies a precise alternative notion of equational theory.

\subsection{Distinct multivalued quantum implications}
Emir and Paseka \cite[Theorems 19--21]{EmirImp} treat an orthogonal lub-complete poset, where every lower bound of a finite set is dominated by a maximal lower bound. Using $L(x,y)$ for the common lower bounds, their Sasaki implication is $x'\vee\operatorname{Max}L(x,y)$ (the set of joins with each maximal lower bound), and Dishkant implication is the dual $y\vee\operatorname{Max}L(x',y')$. The order property $x\le y$ iff the output is the singleton $\{1\}$ characterizes orthomodularity, also for the Kalmbach and non-tollens variants. In contrast the classical implication from minimal upper bounds of $x',y$ characterizes Booleanity via the order property. Theorem 20 identifies the appropriate order-modus-ponens condition with that property. The proof uses the boundary evaluations of each of the five implications; it is not a common residual adjunction for all five. The assumptions of maximal lower bounds and orthogonality cannot be dropped silently. Section 7 of the paper asks for further representation results concerning certain additional implication axioms. These questions complement the partial-residual construction rather than simply impose the Sasaki lattice term on unavailable meets.
\subsection{Classical cut-completion criteria}
Finch's foundational analysis \cite[Propositions 3.1--3.2, 4.1]{FinchOMP} identifies two conditions on an orthoposet. His A-property for an OMP says that if a nonempty family has meet zero and an event $b$ is orthogonal to each member $a_j$, then the meet of the family $b\vee a_j$ exists. Orthomodularity forces such a meet, when it exists, to equal $b$: if $c$ is that meet then $c\ge b$, and $c\wedge b'\le a_j$ for each $j$, giving $c\wedge b'=0$ and $c=b$. Finch proves necessity of the A-property for an orthomodular cut completion. The B-property says that a maximal orthogonal subset of any upper-bound set has exactly that same upper-bound set. Orthomodularity of the cut completion is equivalent to the B-property. For the forward direction use the fact that the maximal family's orthogonal complement has zero meet with the given upper-bound set, and orthomodularity. Conversely choose maximal orthogonal subsets of two cuts, use B to identify their closures, and use maximality of their union to establish the orthomodular criterion. Finally if all orthogonal subsets have joins in the original OMP and the A-property holds, the cut of every maximal orthogonal family is principal. Hence the poset is already a complete OML. These conditions characterize important boundaries of cut completion, and are not assumptions that can be added to solve the unrestricted embedding problem.

\subsection{Coordinatization by partial Baer *-semigroups}
Gudder \cite[Theorems 4.8, 5.4]{GudderPartial} develops a partial-map coordinatization valid for OMPs. A partial residuated isotone map has a largest residual: residuals agree wherever both are defined, their compatible union preserves residuation, and a maximal extension exists. For an orthomodular poset $P$ and $a\in P$, define a partial map $\phi_a(x)=x\wedge a$ on
\[
 [0,a]\cup[0,a']\cup[a,1]\cup[a',1].
\]
Every such $x$ is compatible with $a$; accordingly this formula requires no arbitrary meet. Using maximal residuals and orthocomplementation produces a maximal adjoint $\phi_a^*$. The partial Baer *-semigroup of residuated maps has these adjoints as its closed projections. In the proof, evaluation at $1$ recovers $a$, product of comparable projections recovers the lower projection, and the annihilator operation ensures that every closed projection has this form. Theorem 6.3 further describes a coordinatization by primitive state-conditioning operations under conditionality and a weak reversal law. This latter operational statement needs its hypotheses; the first algebraic coordinatization is not a universal construction of everywhere-defined Sasaki projections or a Hilbert representation. The historical result helps distinguish partial semigroup composition from the earlier result on adjointable orthosets.

\section{Partial quotients, Boolean reflection and state extensions}

A total algebra admits a quotient by an operation-compatible equivalence relation. In a partial algebra one must also determine when the equivalence classes are summable and whether different choices of representatives give the same value. Habil \cite[Sec.~2, Thms.~2.9--2.10]{Habil} considers special OA morphisms: an orthogonality relation between images can be lifted to orthogonal preimages from the corresponding fibers. Under this hypothesis the equivalence classes carry a quotient OA isomorphic to the image. Associativity uses the lifting property and the equality of the two bracketings in the target. His notion of epimorphism is a particular split notion, explicitly distinguished from general categorical right-cancellability. Neither his special maps nor his epimorphisms may automatically be identified with arbitrary OA maps.

Wilce \cite[Thms.~2.2,2.4,4.2,4.4, Cor.~4.5]{WilcePAS} studies partial abelian semigroups (PAS). In this paper faithful means reflecting summability, not injectivity. A null-ideal $J$ gives a faithful congruence
\[
 a\sim_J b\quad\Longleftrightarrow\quad
 \exists x,y\in J:\ a\oplus x=b\oplus y.
\]
The quotient is positive and preserves cancellation when present in the source. For a cancellative unital PAS, the quotient by its least null-ideal is an EA and the null part is an abelian group. The paper also describes a PAS of summable finitely supported $\mathbb N$-valued functions and a surjective summation homomorphism reflecting summability. In the OA case nonzero elements have multiplicity at most one and this gives the familiar finite orthopartition description. The universal cancellative unital image of a general unital PAS is constructed by identifying multisets whose sums agree under all such target homomorphisms; a further positive quotient gives the universal EA image. This may collapse to the trivial object. Thus abstract universal constructions do not circumvent separation obligations.

\subsection{Two-piece pasting and complete context diagrams}
Habil's pasting theorem \cite[Def.~3.1, Thms.~3.6,3.8]{Habil} applies to two OAs sharing corresponding sections, namely sub-OAs of the form $I\cup I'$ with $I$ an order ideal, matched by an isomorphism carrying the ideals to one another. Identify these subsets of the disjoint union, and define sums through representatives lying in a single piece. The section conditions guarantee that every declared orthogonal pair has such representatives and that sums do not depend on the chosen piece. The result is an OA and, if the pieces are both OMPs, orthogonal joins are preserved as least upper bounds and the paste is an OMP. Without the corresponding-section assumption the construction is not always valid.

For the complete Boolean-context family of an OMP, Rogalewicz \cite[Thm.~3]{Rog} proves that the family obeys Dichtl's pasted-family axioms. For a shared nontrivial element $m$ of two blocks, combine a lower section at $m$ from one block with that at $m'$ from the other; extend the resulting Boolean algebra to a maximal block and repeat interchanging the roles. These two mixed blocks produce the required four-cycle for the common element. The theorem does not say that an arbitrary pairwise consistent Boolean diagram is an OMP; the three-cycle requirement of Dichtl is a substantive additional condition.

\subsection{Boolean reflection and concrete point-normalization}
Pt\'ak \cite[Thms.~1--5]{PtakCategories} studies three OMP categories, with morphisms preserving order, complement, center and either sums involving a central summand, all orthogonal sums, or all existing joins. Boolean algebras form both a reflective and a coreflective subcategory in each. The coreflection is the center; the reflection is generated using evaluations into the two-element Boolean algebra. The weakest reflection is always order-reflecting, by a maximal-central-ideal argument separating a specified pair. The orthogonal-sum version is an embedding exactly for set-representable OMPs; the all-existing-joins version is an embedding exactly for the corresponding Boolean OMP class (where zero meet implies orthogonality). This last usage of Boolean must not be confused with distributive total lattices.

Bure\v sov\'a and Pt\'ak \cite[Thms.~2.3,2.5,3.1]{BuresovaPtak} identify points of a concrete OMP $(X,\mathcal L)$ when their event memberships agree. Every event is saturated under this relation, so sending it to its set of equivalence classes preserves and reflects inclusion, complement and disjoint union. A related evaluation representation uses an order-determining family of two-valued states; if all such states are used, every two-valued state of the resulting representation is a Dirac state. This is normalization in the concrete subclass, not a proof of two-valued separation for arbitrary OMPs.

\subsection{Explicit state spaces and extension}
Sultanbekov \cite[Thms.~2.1,2.2]{Sultanbekov} constructs $(3,3)$-homogeneous Greechie OMPs (each atom lies in three blocks of three atoms) with exact state information. His 17-atom example has state space a line parametrized by $x\in[0,2/3]$ and atomic values $x$, $2/3-x$, and $1/3$, found by solving the block normalization equations. Thus states exist but two-valued states do not. The paper gives examples with $k=1,\ldots,7,10,11$ pure states using at most nineteen atoms. This is not a classification of arbitrary OMPs by state space.

Pulmannov\'a \cite[Thms.~5--7]{PulmExtend} studies extension from Boolean sub-$\sigma$-algebras. With a unital set of ambient states and a discrete Boolean subalgebra, choose an ambient state giving each atom probability one and average these with the given atom probabilities; countable additivity normalizes this average. For a lattice logic with a unital state set and in which states with $s(a)=s(b)=1$ have $s(a\wedge b)=1$, a finite sublogic has the state-extension property precisely when Boolean. The Hilbert setting in Theorem~7 uses the commutative von Neumann algebra and extension of a positive normal functional in the separable case considered. These results concern extending states, not a fixed projection-valued representation of a sublogic.

Tkadlec \cite[Thm.~3.7]{TkadlecMax} proves a Jauch--Piron EA with a countable unital family of states is an OML. Earlier lemmas establish the maximality property and strong order determination. For $a,b$, if there is a nonzero common lower bound, average all designated states certain on both $a,b$ with strictly positive weights. The Jauch--Piron condition supplies a common lower bound $c$ certain for the average and hence for every chosen state. Strong order determination forces every common lower bound below $c$, making it the meet. The counterexamples in the same paper distinguish removal of those assumptions: in particular the existence of some countable order-determining Jauch--Piron states need not make the whole state space Jauch--Piron.

\subsection{Incomplete inner-product spaces and generalized observables}
For an inner-product space $S$, splitting subspaces satisfy $S=M\oplus M^\perp$. Pt\'ak and Weber \cite[Thms.~1--4]{PtakWeber} distinguish their OMP $E(S)$ and the complete-cocomplete OMP $C(S)$. They show failure of Riesz interpolation for $E(c_{00})$ and a certain dense hyperplane in an infinite-dimensional Hilbert space where $E(S)=C(S)$. Both OMPs are regular: three pairwise compatible decompositions refine into eight intersections using unique orthogonal decompositions. An atomistic subsequential interpolation property for $E(S)$ implies completeness of $S$: otherwise sequences of atoms approximating orthogonal vectors in the completion (one outside $S$) lead to an impossible splitting. These are structural tests of completeness, not a finite-dimensionality criterion for arbitrary sub-OMPs.

Gudder \cite[Thm.~4.2, Lemma 4.3, Cor.~4.4]{GudderOrder} describes a generalized OA of bounded self-adjoint operators with $A\oplus B=A+B$ when $AB=0$. Self-adjointness gives $BA=0$. Associativity uses $AB^2=0\Rightarrow AB=0$, and $A^2=0$ forces $A=0$. The induced logical order is $A\preceq B$ iff $AB=A^2$, and the interval below the identity is precisely the usual projection OMP. Pulmannov\'a and Vincekov\'a \cite[Thm.~5.2]{PulmOrder} give the compatibility criterion $AB=(A\wedge_{\preceq}B)^2$, using their meet theorem and the orthogonal decompositions through this meet. This is not the order of positive effects, and a generalized OA of observables is not the same object as a sequential EA.

\subsection{Finite generation does not imply finite structure}
An instructive theorem of Rogalewicz \cite[Propositions 4--5, Example 6]{RogGenerate} distinguishes generation in the partial logic sense from generation by all lattice operations. For a logic generated by $n$ elements, any state is determined by the values on these elements: the equalizer of two states agreeing on the generators is a sublogic. Thus if $L$ is concrete its separating two-valued state set has cardinality at most $2^n$, so its set representation gives $|L|\le 2^{2^n}$. The proof uses partial closure and the order-determining property; no arbitrary assignment of two-valued generator labels is asserted to be realizable. In the same article an infinite five-generated nonconcrete logic is constructed by an explicit Greechie diagram; all proper sublogics of this example are concrete. Accordingly finite generation alone imposes no general local finiteness theorem.

\subsection{Classical kernels as covers, not embeddings}
Navara \cite[Proposition 3.2, Theorems 3.4, 3.6]{NavaraKernel} studies concrete logics that are kernels of group-valued measures on Boolean algebras. Products, Boolean powers and horizontal sums are closed constructions in the class. Theorem 3.6 combines this with the earlier concrete logic cover to give a surjective homomorphism from a kernel logic to any OMP, mapping the center onto the center and lifting every finite compatible set to a compatible set. The kernel logic cover is a Boolean power of a horizontal sum of Boolean algebras. Consequently algebraic covers can be built from fairly restricted classical fragments, even for nonconcrete targets. They do not furnish faithful embeddings. Theorem 4.2 further shows there is no fixed commutative group whose valued measures give all kernel logics; the value group is part of the representation data.

\section{Decomposition models, induced graphs and topological structure}
\label{sec:decomp}

A useful survey must include models other than substructures of Hilbert lattices. Decomposition logics illustrate the difference between orthomodularity, geometry, and state existence particularly well.

\subsection{Factor pairs and regularity}

For a nonempty set $X$, call a pair of equivalence relations $(\theta,\theta')$ a factor pair if the natural map to the two quotient sets is a bijection:
\[
 X\longrightarrow X/\theta\times X/\theta',\qquad
 x\longmapsto([x]_\theta,[x]_{\theta'}).
\]
Equivalently the relations have diagonal intersection and universal relational composition (and commute under that composition). The notation $\theta'$ here denotes the second member of a specified pair, not a complement determined by $\theta$ alone. The order on factor pairs includes the order-containment and commutation conditions in Harding's relation-algebra construction; the last condition must not be silently dropped. Complement interchanges the members, and in the orthogonal case the sum is
\[
 (\theta,\theta')\oplus(\phi,\phi')
       =(\theta;\phi,\theta'\cap\phi').
\]
Harding \cite[Thm.~3.5, Secs.~4--5]{HardingDecomp} proves the corresponding construction for a relation algebra, as well as its specialization to decompositions of topological, relational and algebraic structures. His proof uses relational composition commutation identities to establish transitivity of the factor-pair order, and the Boolean behavior of commuting factors proves the orthogonal join formula and the orthomodular law. This includes idempotents of a ring and complementary pairs in bounded modular lattices by suitable specialization. Conversely, the same paper gives in Theorem~7.7 a finite OMP admitting no complement-and-orthogonal-sum homomorphism to a nontrivial relational OMP or OML. The proof pastes three copies of a double-kite configuration along a new test: any image forces each designated middle element to zero, yet those three elements form a test, giving $0=1$. Thus the decomposition construction is not a universal OA or OMP representation.

In a bounded modular lattice the section of a complementary pair has a transparent form. If $(a,b)$ is a complementary pair and $(x,y)\le(a,b)$, then
\[
 (x,y)\longmapsto (x,y\wedge a),\qquad
 (u,v)\longmapsto (u,v\vee b).
\]
These maps give a complementary-pair poset isomorphism between the principal section and the pair structure of $[0,a]$. The inverses use the modular law, for instance $(y\wedge a)\vee b=y$ when $b\le y$ and $a\vee b=1$. Harding and Yang \cite[Thms.~3.1--3.2,4.1]{HardingSections} also give the corresponding ring corner construction, $[0,e]$ in the idempotent poset being the idempotent poset of the unital corner ring $eRe$. In strongly honest categories they identify the section of a binary decomposition of an object $A$ with decompositions of its first factor, using refinement into three factors and cancellation. This is a genuine section theorem, but does not give a factorization theorem for every abstract OMP.

Regularity means that every pairwise compatible set is contained in a Boolean subalgebra. The requirement is stronger than the orthoalgebra condition and is not part of the definition of every OMP. In \cite[Thm.~4.9]{HardingRegular}, the proof that relation-algebra factor-pair posets are regular reduces to pairwise compatible triples, verifies the existence of all eight Boolean cells given by choices of complements, and proves that their orthogonal sum is the unit. This relation-algebra proof explains why pairwise compatibility can safely be promoted to joint compatibility in those particular models. The abstract experimental-system axioms of \cite[Thm.~3.8, Props.~3.9--3.11]{HardingExp} likewise yield a regular OMP of binary experiments with finite Boolean subalgebras arising from multi-outcome experiments; the weakened two-experiment form of the third axiom preserves the regular OMP conclusion but not the entire decomposition condition. The distinction is relevant whenever one wants to infer that a local model constructed from pairwise tests has an actual joint measurement.

\subsection{State existence and automorphisms of factor-pair logics}

The finite-dimensional rank state does not automatically extend to infinite dimension or to every algebraic decomposition logic. Harding \cite[Thms.~3.3--3.5]{HardingStates} proves that a nonzero vector space $V$ over $\mathbb F_2$ has a state on its factor-pair OMP exactly when $V$ is finite dimensional. In finite dimension the state is the normalized dimension of the first summand. In infinite dimension $\kappa$, split $V$ into two subspaces of dimension $\kappa$. Copies of the factor-pair OMP of $\mathbb F_2^3$ extend along chosen bases into $V$ in such a way that either member of the split can be the image of an atom. The small factor-pair OMP forces every atom to receive probability $1/3$. Therefore both complementary members would have probability $1/3$, contradicting their sum being $1$. For a set $X$, a state on its decomposition OMP exists exactly when $X$ is finite and has at least two elements; in that case the logarithm of a quotient cardinality normalized by $\log|X|$ is additive under independent factors. Infinite $X$ admits the underlying set of an infinite vector space over $\mathbb F_2$, hence inherits the obstruction. He further constructs a finite stateless OMP embedded into the factor-pair OMP of a countable set, but into none of a finite set: paste four copies of the small three-dimensional factor-pair OMP with a new four-atom test requiring $4/3=1$. Thus finite source size does not generally entail finite host size even in a fixed family of non-Hilbert models.

Automorphisms of decomposition logics also exhibit distinctive combinatorics. Hannan and Harding \cite[Prop.~3.2, Thms.~4.27,5.22]{HardingAut} study how a permutation of $X$ acts by transporting its factor pairs. For finite $X$ the induced map is injective except for sets of prime cardinality or size four (with trivial boundary cases separated in the paper). For the case $|X|=27$ they prove surjectivity by reconstructing regular equivalence relations, special permutations of small blocks and the original points. Specifically, suitable incidence patterns of two small blocks having singleton intersection reconstruct each point; combinatorial uniqueness ensures the induced permutation is independent of the chosen blocks. Finite cardinality then makes the chain of injective homomorphisms between automorphism groups into isomorphisms. The paper solves other cardinality cases and formulates a broader conjecture. It is inappropriate to infer that all OMP automorphisms arise from operators of a Hilbert model: even the concrete decomposition family requires nontrivial incidence reconstruction.

\subsection{A category-theoretic source of OMPs and OAs}

In \cite[Thm.~3.4]{HardingCategory}, the binary disjoint decompositions of an object in an honest category form an OA. The proof of associativity of partial addition refines nested ternary decomposition diagrams into a common fourfold decomposition, with the pushout conditions of honesty ensuring that disjointness is preserved. Commutativity interchanges two factors, unique complement deletes the terminal residual factor, and a decomposition orthogonal to itself must have trivial first factor. This is a categorical explanation of the OA axioms, not a claim that any category with products suffices.

A parallel construction in a dagger biproduct category distinguishes weak projections and decompositions \cite[Thms.~3.6,4.17]{HardingCQM}. Weak projections are self-adjoint idempotents admitting an orthogonal complementary idempotent with sum equal to the identity. Their order is $p\le_w q$ precisely when $pq=qp=p$. The sum of orthogonal weak projections is their join, and the orthocomplement is the specified unique companion; direct multiplication verifies the order and orthomodular law. By contrast, the OA of genuine projections is obtained from unitary decompositions of objects into biproduct summands. Its partial sums require a suitable unitary decomposition. The two structures agree under the strong splitting hypothesis discussed in Section~5 of that paper. This is one more example of the difference between an abstract order relation on idempotents and actual realization by decompositions.

Harding extends this approach to dynamics \cite[Thm.~6.2, Def.~6.3]{HardingDyn}. The functor category for actions of the additive group $\mathbb R$ encodes an object with an internal time evolution. With the appropriate very strongly honest, biproduct or dagger biproduct assumptions, its decomposition structure is again an OA in the corresponding sense. An observable associated with a finite decomposition and scalars $\lambda_i$ acts by the one-parameter family
\[
 E_t^H(x_1,\ldots,x_n)=
 (E_{\lambda_1t}^{(1)}x_1,\ldots,E_{\lambda_nt}^{(n)}x_n),
\]
in the product case. This provides an abstract analogue of the time evolution associated with a finite spectral decomposition. It does not supply the spectral theorem or all-order moment positivity for an arbitrary OA. The action on the event structure itself may lose phase information, as the paper explains in comparing object automorphisms and decomposition automorphisms.

\subsection{Graph embedding is not event embedding}

Harding and Salinas Schmeis \cite[Thms.~2.6,3.1,3.3, Cor.~3.8]{HardingGraphs} distinguish orthogonality graphs and complete event diagrams. For every finite graph there is a linearly independent family of real vectors realizing exactly its adjacency as orthogonality. One may see this directly from a positive definite Gram matrix $I+\epsilon A_{\mathrm{nonedge}}$ for sufficiently small $\epsilon>0$. This produces nonzero inner products at precisely the nonedges. The paper also proves that every finite graph embeds strongly as orthogonality between atoms of a finite OML. The proof augments existing lattice elements by Boolean tags to make subset membership detectable by joins and successively uses coatom/atom extensions to insert new vertices while preserving earlier orthogonality. Finally compactness in the language of OMLs with constants yields an atomic OML whose atom orthogonality graph contains any given graph as induced subgraph. These facts give impressive freedom of orthogonality-only data. They do not guarantee that a set of three mutually orthogonal atoms sums to one or that a specified nonorder inequality of an OMP is preserved.

The same paper exhibits a finite Greechie configuration in complex dimension three not found in real dimension three, using mutually unbiased bases and an orthogonality relation between centers. This fixed-dimensional difference is consistent with the fact that realification converts a complex projection representation into a real one of twice the dimension. A field separation assertion without prescribed dimension is a different problem.

\subsection{Topological and selective-set representations}

Harding and Pt\'ak \cite[Thms.~6--9]{HardingSet} show that, for an OMP $P$ and a specified Boolean subalgebra $B$, one can find order-separating two-valued functions preserving complement and additive when required by $B$ and centrality. They construct suitable ideals extending prescribed separations, and evaluate $a$ at the maximal central ideals defining these functions. Their set representation is faithful on order and complement and preserves the Boolean operations on $B$ and those pairs involving a central element. It does \emph{not} make the set of all these functions into a collection of ordinary quantum states additive on every orthogonal pair. This explains how even stateless OMPs possess such limited set representations. The topological form is a compact Hausdorff closure space, which need not be a topological space closed under finite unions of closed sets.

Topology introduces another distinction. Harding \cite[Props.~3,6,7]{HardingTopo} gives a Boolean algebra carrying a metric topology under which complement and partial orthogonal addition are continuous and orthogonality is closed, yet the everywhere-defined Boolean join is discontinuous. For the Cantor set with ternary $0,2$ expansions, the metric uses ordinary distance between points with rational difference and distance $2$ otherwise. Complement preserves this distance, and disjoint union is ordinary addition. Taking an irrational Cantor point $x$ and a point $y$ whose first $n$ digits are $2$ and remaining digits zero, as $y$ tends to $1$, the join $x\vee y$ remains irrational, staying outside the rational neighborhood of $1$. Thus even the topology of a Boolean OA cannot always be used to recover every Boolean operation continuously. The compact case is different, as Wilce's result quoted in that paper shows.

\subsection{Short contexts and recovery of operator-algebra structure}

Harding and Heunen \cite[Prop.~3.2, Thms.~3.3,3.7,3.12 and discussion after Thm.~3.14]{HardingShort} show that much of the context-based topos approach to quantum mechanics survives restriction to Boolean projection algebras of at most eight elements. The reason for the Kochen--Specker statement is precise: a global selection of Boolean characters on these short contexts defines a two-valued map on projections by evaluating each four-element context. Additivity for an orthogonal pair is checked in the at most eight-element context it generates. Conversely a two-valued state restricts to a compatible selection. For von Neumann algebras with no type I$_2$ summand, state-measure correspondence persists at the short-context level: the local measures determine a finitely additive projection state, which extends to the algebra using the theorem for this class. However, the local countable-additivity condition used to single out normal states on the full context category collapses to finite additivity on finite contexts. The short-context approach must therefore distinguish what is reconstructed and what is forgotten.

Harding and Lindenhovius \cite[Thms.~2.19--2.21,3.16]{HardingOrthoGeom} extend the context-incidence reconstruction to orthogeometries and AW$^*$-algebras. For OMPs, the points and lines are Boolean subalgebras of four and eight elements respectively. Their morphisms are partial functions satisfying additional geometry-preservation conditions; the associated functor is full and faithful on proper objects and proper morphisms in the specified sense, with trivial-object exceptions. In the complete case the morphisms must preserve arbitrary joins. The operator-algebra bridge uses the AW$^*$ extension of Dye's theorem: with no type I$_2$ summands in the domain, an ortholattice homomorphism of projection lattices preserving arbitrary joins extends uniquely to a normal Jordan homomorphism. Uniqueness follows by determining a normal Jordan map from its values on projections of commutative AW$^*$-subalgebras and expressing all algebra elements as sums of self-adjoint elements. The reconstruction does not recover an orientation of associative multiplication from projection order alone. This is where the present OMP survey meets the separate Jordan and partial Boolean surveys.

\subsection{Orthogonality reconstruction and stronger maps}
The closure construction from a binary orthogonality relation and the event algebra supplied by a poset give fundamentally different objects. In Zapatrin's criterion \cite[Theorem 3]{ZapatrinPol}, the polar lattice of a symmetric polarity is orthomodular exactly if restricting to each closed subset and taking relative closure agrees with the induced closure from the full polar lattice. Translation of the relative orthogonal-complement identities is the core of the proof. Merely taking double polar closure does not automatically give an orthomodular completion.

Paseka and Vetterlein characterize finite-rank linear orthogonality spaces as irreducible strongly irredundant Dacey spaces \cite[Theorem 5.6]{PasekaOrtho}. The line axiom replaces a point by another in the same two-point closure, switching orthogonality to the fixed point. In the converse argument the Dacey condition makes the closure lattice orthomodular, strong irredundancy makes singleton closures atoms, and finite length gives modularity and exchange. All three extra structural hypotheses matter.

A map $f:X\to Y$ has an orthogonality adjoint $g:Y\to X$ if $f(x)\perp y$ iff $x\perp g(y)$. Paseka and Vetterlein \cite[Theorem 4.10]{PasekaAdjoint} prove that adjointability of every inclusion of a closed subspace implies the Dacey condition and, if the orthoset is atomistic, the covering property. If a maximal orthogonal family fails to span the prescribed closed subspace, the adjoint of the inclusion of the orthogonal annihilator yields an additional orthogonal point there, contradicting maximality. A horizontal sum of four- and eight-element Boolean algebras gives a counterexample to the converse, owing to failure of covering. The closure-lattice functor on irredundant orthosets is faithful and dagger essentially surjective \cite[Theorem 6.7]{PasekaAdjoint}, but neither adjoint exists in the indicated categories \cite[Proposition 6.8]{PasekaAdjoint}. This cautions against identifying a closure construction with a universal completion.

Korbela\v{r}, Paseka and Vetterlein \cite[Theorem 4.7]{KorbelarQuad} show that a non-Boolean quadratic orthoset of rank at least four is the projective orthogonality space of a transitive quadratic space. In fixed finite rank the coordinatizing field is Pythagorean and formally real, and their Theorems 5.5--5.6 give a minimal Hilbert-field example embedded in every member of the specified class. Partially embed subfields of the Hilbert field into the target, extend across a root of $T^2-(a^2+b^2)$ using the Pythagorean property, and take a maximal extension by Zorn's lemma. This is not a characterization of all OMPs by ordered-field geometries; it uses the quadratic and rank conditions and distinguishes an algebraic Hilbert field from a complete real Hilbert space.

\subsection{Linear closure and splitting-set completeness}
The classical orthogonality-space analysis of Hedl\'ikov\'a and Pulmannov\'a \cite[Theorems 3.4--3.5]{HedlikovaPulm} distinguishes the lattice of linear subsets $K$ from the lattice of orthogonally closed subsets $L$. In the antireflexive strongly irredundant case with $K$ modular, the cut completion of splitting subsets is the polar lattice. Orthomodularity of the latter is equivalent to all closed subsets being splitting, to completeness of the splitting-subset structure, and to the closure of every orthogonal family being splitting. For the last implication, choose a maximal orthogonal family in a closed subset. If its closure is splitting but does not exhaust the original subset, linear decomposition and atomic exchange furnish another orthogonal element, contradicting maximality. The assumptions on $K$ and the singleton closures distinguish this from automatic orthomodularity of arbitrary graph closures.

Pulmannov\'a \cite[Theorem 2]{PulmRepresentation} obtains a related characterization from pure states of a sigma-orthomodular poset under the minimal-superposition and supported-state hypotheses. The lattice of closed subsets of the pure-state space is orthomodular precisely when each event has a join with each atom. The covering property and decomposition of an atom relative to an event and its orthocomplement permit one to prove that a maximal orthogonal family spans every closed subset; conversely those properties reconstruct the atom join. The coordinatization is conditional on the specified superposition structure, not a universal Hilbert completion of OMPs.

\section{States: definition, separation, extension and finite certificates}
\label{sec:states}
A state is a morphism from the partial algebra to $[0,1]$ with the sum defined on pairs whose ordinary addition is at most one. It is not required to preserve sharpness. The state space is convex; a two-valued state has range in $\{0,1\}$. A family of states is separating if for unequal events some state assigns different values, and order determining if
\[
a\le b\quad\Longleftrightarrow\quad \mu(a)\le\mu(b)\text{ for every state in the family}.
\]
Order determination implies point separation by antisymmetry; the converse need not hold. State separation in these two senses and representation by projections are not interchangeable.

\subsection{The finite state polytope}
Let a finite OA $A$ be given by its partial-addition table. Let $m=|A|$, number the event labels, and use standard basis vectors $e_a$ in $\mathbb R^m$. Form the matrix of equations with rows
\[
e_0,\quad e_1,\quad e_a+e_b-e_c \qquad (a\oplus b=c),
\]
and corresponding right sides $0,1,0$. Write it as $Mv=b$. The state polytope is exactly $K_A=\{v:Mv=b,\ v\ge0\}$. The upper bound $v(a)\le1$ follows from the complementary-sum equation and $v(a')\ge0$. It is compact whenever nonempty. A nonempty rational compact polytope has a rational vertex, giving a rational state certificate. For absence of states one has the following certificate.
\begin{proposition}[Dual feasibility and separation]
The state space $K_A$ is empty if and only if some rational vector $y$ satisfies $M^Ty\ge0,\ b^Ty<0$. Assume $K_A\ne\varnothing$. The full state space fails to distinguish $a,b$ exactly when the maximum and minimum of $v(a)-v(b)$ over $K_A$ are both zero. All states satisfy $v(a)\le v(b)$ iff
\[
M^Ty\ge e_a-e_b,\qquad b^Ty\le0
\]
for some dual vector $y$.
\end{proposition}
\begin{proof}
The infeasibility alternative is Farkas' lemma for the cone generated by the columns of $M$; it also follows by separating $b$ from that closed polyhedral cone. Rational coefficients admit a rational solution to the associated finite system, after rescaling the strict inequality to $b^Ty\le-1$. Both extrema exist by compactness. Maximizing $(e_a-e_b)^Tv$ subject to equality and nonnegativity has dual minimization of $b^Ty$ under $M^Ty\ge e_a-e_b$. Feasibility and boundedness give strong duality and attainment. A rational optimal certificate exists because all constraints are rational.
\end{proof}
These linear certificates are genuine finite proofs of state obstructions. They are weaker than a general characterization of Hilbert representability but stronger than merely failing to find a state by sampling.

Enumerate all binary assignments to event labels; retain those in $K_A$. Let $X$ be the retained set and $S_a=\{\mu\in X:\mu(a)=1\}$. Partial sums become disjoint unions and complements become complements. The map is injective exactly when binary assignments separate labels and order reflecting exactly when they determine order. Conversely any such subset realization supplies binary states by evaluation at its points. For finite $A$ one may restrict an arbitrary set realization to finitely many points distinguishing the relevant pairs. A bound of $\binom m2$ points suffices for injection and $m(m-1)$ directed witnesses for order reflection, if the corresponding representation exists. This is an existence bound for Boolean representations, not for general Hilbert representations.

In the triangular OA of the preceding section, $m_a=m_b=m_d=1/2$, $m_c=m_e=m_f=0$ is an allowed real state with complementary values at the primes. Any binary state has at most one of $a,b,d$ equal to one. Since pairwise orthogonal triples necessarily have sum at most one under OMP states, this real state cannot extend to an OMP via any sum-preserving embedding. But the displayed four-point Boolean representation is injective. Thus existence of a weak Boolean representation and state-surjective completion are different questions.

\subsection{Vector states and sharp projection realizations}
For any projection model $\rho:A\to\mathcal P(H)$ and unit vector $\xi$, $\mu_\xi(a)=\langle \rho(a)\xi,\xi\rangle$ is a state. If $\rho$ is injective then vector states separate points: a nonzero self-adjoint operator has a nonzero quadratic form by polarization. If $\rho$ reflects order then vector states determine order. Indeed for projections $P,Q$, $P\le Q$ is equivalent to $P\le_{\rm op}Q$ in the positive-operator order, as follows by testing on the range of $P$. If $\rho(a)\not\le\rho(b)$, then some unit $\xi$ has $\langle(\rho(a)-\rho(b))\xi,\xi\rangle>0$. Therefore
\[
\begin{array}{c}
\text{order-reflecting projection model}\\
\Downarrow\\
\text{order-determining state family}\\
\Downarrow\\
\text{point-separating state family}\\
\Downarrow\\
\text{a state}
\end{array}
\qquad
\begin{array}{c}
\text{weak projection embedding}\\
\Downarrow\\
\text{point-separating state family.}
\end{array}
\]
The reverse arrows have not been assumed. No nontrivial OA with an empty state space has a projection model. Greechie's lattices without states \cite{Greechie} provide a historical source of such nonrepresentability. Conversely, the full Hilbert projection lattice of finite dimension at least three has no two-valued state: Gleason's theorem would represent such a state by a density operator, whose expectation is continuous along the connected rank-one projection space and would then be constant in $\{0,1\}$, inconsistent with a rank-one decomposition of the unit. Thus two-valued state obstructions should not be confused with failure of projection representation.

\subsection{Local and global state extension}
Suppose $A$ is covered by Boolean blocks and every required sum lies in one block. A state on $A$ is exactly a family of block states agreeing on overlapping elements: agreement makes the values well-defined, and coverage of sums supplies additivity. There is a useful special case on a tree of finite Boolean contexts with running intersection (nodes containing a label form a connected subtree), and common subalgebras on every edge. Every state on one root context extends to a consistent family on the tree. On each child, restrict the parent state to the edge subalgebra. Each edge atom is a union of child atoms; distribute its prescribed mass among them. Proceed away from the root. Because the incidence graph is a tree and occurrences are connected, there is no other previously fixed marginal at that child. This is a statement about states, not necessarily about arbitrary extra source-order constraints or sharp representation.

The corresponding finite classical distribution gluing has a closed formula. For probability distributions on sets of variables $X_1,X_2$ with common marginal $p_D$ on shared variables $D$, define
\[
p(x_1,x_2)=
\begin{cases}
p_1(x_1)p_2(x_2)/p_D(d),&x_1|_D=x_2|_D=d,\quad p_D(d)>0,\\
0,&\text{otherwise}.
\end{cases}
\]
Summing over omitted variables gives each prescribed marginal: the sum of matching second weights is $p_D(d)$, and when $p_D(d)=0$ every weight above that marginal is zero. Iteration solves the finite-tree problem. This construction uses conditional distributions, not distributivity of noncommuting projections. Failure of classical cycle marginal extension and impossibility of a projection model are different phenomena.

\section{Universal projection algebras and a hierarchy of proof obligations}
\label{sec:universal}
For a finite OA or OMP $P$, take one formal self-adjoint generator $p_a$ for every event, and let $\mathcal F$ be the unital free complex $*$-algebra on these generators. Impose
\[
p_0=0,\quad p_1=1,\quad p_a^2=p_a,\quad p_{a'}=1-p_a,\qquad
p_a+p_b=p_c,\quad p_ap_b=0 \quad(a\oplus b=c).
\]
The product relation follows in any bounded projection model from the sum relation; including it makes the degree requirements explicit. A representation of these relations by projections on a nonzero Hilbert space is precisely a unital additive projection model of $P$.

The quotient $*$-algebra may have no nonzero bounded unital representation. The universal $C^*$-algebra $C^*(P)$ is the completion in the supremum of operator norms over all projection representations, mod the null ideal; use the zero algebra if there are none. This supremum on any polynomial is finite because each generator is a contraction, and the norm of each word is at most one. It is enough to use separable cyclic representations: a unit vector witnesses the norm of a nonzero polynomial to arbitrary precision, and the cyclic subspace generated by the countably many words reduces all self-adjoint generators. Thus there is no cardinal-size obstruction in defining the supremum.
\begin{theorem}[Universal-algebra separation]\label{thm:univ}
For finite nontrivial $P$, a projection model exists iff $C^*(P)\ne0$. A weak embedding exists iff $p_a-p_b\ne0$ for every $a\ne b$. An order-reflecting weak embedding exists iff $(1-p_b)p_a\ne0$ for every directed source nonorder $a\not\le b$, in the same universal algebra.
\end{theorem}
\begin{proof}
The existence statement is the universal construction together with faithful representation of a nonzero $C^*$-algebra. If $\rho$ is a weak embedding, distinct labels have different images, so their difference cannot vanish universally. Conversely if no label difference vanishes, choose a faithful unital representation of the universal algebra. Every nonzero difference stays nonzero, giving injection. Projection order holds exactly when the displayed product vanishes. Faithful representation preserves and reflects its nonvanishing. Directed nonorders include at least one direction for every pair of distinct labels, so order reflection entails injectivity.
\end{proof}
This equality criterion has precise logical content but is not an algorithm. One can replace faithful universal representation by finitely many witnesses on a direct sum: choose independently a representation and a vector for each desired nonzero polynomial, and take their sum. A failure in one block persists in the direct sum. For finite source labels one may thus demand a single separable Hilbert space. For finite-dimensional witnesses the argument applies only when each individual witness can be chosen finite dimensional; a dimension bound then depends on those spaces.

\subsection{Residual finite dimensionality and dimension tests}
A nonzero algebra is residually finite dimensional (RFD) if its finite-dimensional $*$-representations separate all elements. If $C^*(P)$ is RFD then each nonzero label difference or nonorder polynomial of Theorem~\ref{thm:univ} has a finite-dimensional witness, and finitely many combine to a finite weak or order-reflecting embedding. RFD is stronger than necessary: only a prescribed finite family of polynomials needs separation. It cannot be inferred from faithful infinite-dimensional realization.

Fritz \cite[Corollary 13]{Fritz} proves that infinitely many finite hypergraph algebras are not RFD. A distinction must be maintained between a nonzero algebra with no nonzero finite-dimensional representation, and a non-RFD algebra whose finite representations may still separate some or all prescribed labels. Non-RFD is a statement about the intersection of kernels, whereas weak embedding needs only finitely many label differences. Similarly a quotient cannot be assumed to reflect the input presentation: equations in a universal algebra may identify labels whose distinctness is part of the source problem.

For fixed dimension $d$ over real or complex field the same relations are polynomial equalities in matrix coordinates. Positive witnesses of distinction and nonorder are
\[
\operatorname{tr}((P_a-P_b)^*(P_a-P_b))>0,\qquad
\operatorname{tr}(P_a(1-P_b)P_a)>0
\]
respectively. The second expression is the squared Hilbert--Schmidt norm of $(1-P_b)P_a$. Real and imaginary coordinates (only real coordinates in the real case) give a finite existential formula in real closed fields. Truth is decidable for algebraic input. Thus unbounded finite-dimensional existence is semidecidable: enumerate $d=1,2,\dots$ and run the exact test. This yields no uniform dimension cutoff.

For finite diagrams in the pure projection/sum language, real and complex existence coincide without preserving the dimension: a complex projection model can be realified, viewing each complex linear map as a real linear map. This preserves products, sums, complements, norms and distinctions. Conversely a real model complexifies. Strong lattice operations survive complexification of closed real subspaces, but dimension bounds change: complex dimension $d$ becomes real dimension $2d$, and a real dimension $d$ model yields a complex dimension $d$ model. Exact fixed-dimension spectra may differ.
\subsection{Finite diagram generation and the scope of classification}
McKay, Megill and Pavi\v{c}i\'{c} \cite[Theorem 2.5]{McKayGreechie} establish an isomorph-free generation algorithm using a canonical deletion orbit. An allowed new block is accepted when the deletion of that block belongs to the chosen canonical orbit of the expanded diagram; induction over size establishes the representation of each accepted isomorphism class once. Their Theorem 2.3 recalls that a finite-block Greechie diagram satisfying the axioms determines a unique OMP up to isomorphism, and absence of four-cycles determines when this OMP is a lattice. This is not an enumeration of all finite OMPs: block intersections of larger size may occur. Nor does passing the Greechie axioms certify Hilbert representability.

Svozil and Tkadlec \cite[Propositions 3.5, 3.10]{SvozilTk} prove that a loopless Greechie logic admits a full set of two-valued states. The finite-block weight conditions require exactly one atom of weight one in each block. A designated atom receives weight one; the weights extend outward along incidence distance, choosing one atom of weight one in each previously unassigned block and maintaining the required weight at a designated nonorthogonal atom by adjusting choices along the unique path. Fullness follows from the resulting pair witnesses. Their examples distinguish full, separating, unital and merely nonempty state spaces. This illustrates why combinatorial tree propagation can solve a classical-state problem without resolving nonclassical projection realization.

\subsection{Two-context state consistency and extension}
Bure\v{s}ov\'a, Pt\'ak and \v{S}evic \cite[Theorem 2.5, Propositions 2.7--2.9]{BuresovaSim}, in a 2026 preprint, consider simultaneous extension of states $s_A,s_B$ on Boolean subalgebras $A,B$ of $L$. The necessary compatibility here concerns all mixed-order comparisons: for $a\in A,b\in B$ one requires $s_A(a)\le s_B(b)$ when $a\le b$, and the reverse inequality when $b\le a$. This is stronger than agreement on common elements. Theorem 2.5 proves sufficiency if $L$ has an order-determining set of two-valued states. Embed by $a\mapsto\{s:s(a)=1\}$, apply the classical Boolean extension result to the two subalgebras of the powerset of states, and restrict to the original logic. Proposition 2.7 gives the necessary condition that for every $a\nleq b$ some (not necessarily two-valued) state takes value $1$ at $a$ and $0$ at $b$. Otherwise the two four-element Boolean subalgebras furnish an immediate failed extension. Proposition 2.8 proves the single-context extension property under this weaker assumption by weighting states concentrated on each atom of a finite Boolean subalgebra, followed by compactness. A finite nonconcrete Greechie lattice with simultaneous extension (Proposition 2.9) shows that the stronger sufficient hypothesis is not necessary. The general question raised in that manuscript is whether the weaker $0$--$1$-distinguishing property already guarantees simultaneous extension on two contexts. This scalar extension problem is different from the fixed-chart transport of operator representations below: even global extension of a scalar state does not identify a common Hilbert-space representation of two sets of projections.

\subsection{Classical state extension and orthogonal-vector measures}
Pt\'ak \cite[Theorems 4--5]{PtakHidden} shows that a two-valued measure on a concrete Boolean sublogic extends to a larger concrete logic while avoiding a specified event, provided no value-one event of the Boolean algebra lies below that event. Given finitely many required value-one events their Boolean intersection has value one, so contains a point outside the forbidden event. Point evaluation satisfies all these finite requirements; compactness of the space of two-valued states gives a common extension. Every concrete logic further admits a set representation on its two-valued states in which each two-valued state is concentrated at a point. This last property is a choice of representation, not a claim that every existing representation of a concrete non-Boolean logic has it.

For vector-valued extension there is a sharp change of behavior when leaving finite-dimensional codomains. Avallone and Hamhalter \cite[Example 1.3, Theorem 1.4]{AvalloneHam} demonstrate that infinite-dimensional richness of Hilbert-space-valued orthogonal measures need not ensure extension into the same Hilbert space. Assume instead a unital logic in which each scalar state is realized as the squared norm of an orthogonal vector measure. Given an orthogonal vector measure $m$ on a Boolean subalgebra, first extend the scalar state $\|m(\cdot)\|^2$ after normalization, then choose a vector realization $n$ of the extended state. On the original Boolean subalgebra the two Gram matrices coincide since $(m(P),m(Q))=\|m(P\wedge Q)\|^2$; consequently the assignment $n(P)\mapsto m(P)$ extends to an isometry on the closed linear span of these vectors. Enlarge the target Hilbert space to accommodate the orthogonal complement, extend the isometry and transport the measure. This contrasts with the earlier finite-dimensional richness equivalence and does not produce a faithful representation of events by projections.

\section{Probability, measure and observable refinements of event structures}

\subsection{Full families of states and numerical representations}
A set of states separating elements need not reflect the order: the latter asks for every $a\not\le b$ a witness $s(a)>s(b)$. Tkadlec \cite[main theorem, pp.~27--28]{TkadlecFunction} corrects an earlier numerical characterization and proves that the OMPs with a full (order-determining) set of states are exactly the numerical structures $P\subseteq[0,1]^S$ satisfying certain axioms: a nonzero event exceeds $1/2$ somewhere, the complement $1-f$ belongs to $P$, all pointwise sums $f+g\le1$ belong to $P$, and each such pair has a least upper bound in $P$. The proof compares the existing least upper bound with the numerical sum. Any difference is itself in $P$ and bounded by $1/2$ pointwise, hence zero. Therefore orthogonal joins are numerical sums and the orthomodular law follows. The example in the same paper satisfies the first three axioms but fails the fourth, and is not an OMP. Closure of feasible numeric sums alone is not enough.

Dorfer, Dorninger and L\"anger \cite[Lemma 3.1, Thm.~3.2]{DorferNumeric} characterize algebras of $S$-probabilities when $|S|=2$. Their nontrivial events are an antichain in $[0,1/2)\times(1/2,1]$ and its pointwise complements. If two distinct elements of that antichain were comparable, adding the first to the complement of the second would produce an inadmissible nonunit event exceeding $1/2$ in both coordinates. Hence the resulting algebra is a two-element algebra or a horizontal sum of four-element Boolean blocks. This is a complete classification for two numerical coordinates, not a result about OMPs with two atoms or Hilbert dimension two.

Tkadlec \cite[Thm.~2.6,3.6]{TkadlecBoolean} shows that Boolean orthoposets (in the sense that zero meet forces orthogonality) have a full set of two-valued states. A maximal Frink-style ideal extending the required separation must decide each complementary pair, and its characteristic function separates the two events. If such a Boolean orthoposet is orthocomplete, a maximal orthogonal family of common lower bounds has a sum that is their greatest lower bound, and the resulting lattice is Boolean. In concrete logics, additional countable-coarsening conditions on coverings of intersections also force Boolean structure under the hypothesis that every state is Jauch--Piron \cite[Thm.~3.3]{TkadlecCompat}. The proof chooses a countable coarsening of state-supported subsets of an intersection and point-witnesses separating each distinct pair; a convex average certain on the intersection yields an event covering all witnesses, hence the entire intersection.

Navara and Tkadlec \cite[Thms.~2.10,3.3]{NavaraAut} prove that automorphisms of a gigantic separating representation are carried by homeomorphisms of the associated closure space. The point map carries the inverse action on events, and continuity follows from preimages of unions of basic open events. They further construct a concrete strong enlargement with prescribed Boolean center and prescribed automorphism group by building a family of rigid concrete extensions over a filter of the Stone space. The theorem is for concrete logics with specified extension semantics, not a universal automorphism realization theorem for Hilbert subspaces.

Pt\'ak and Wright \cite[Thms.~2.2--2.4]{PtakWright} obtain any logic as a strong homomorphic image of a concrete logic by taking a horizontal pasting of maximal Boolean algebras, a central Boolean power, and a strong map back to the original. Their strong homomorphism is a surjection with a suitable lifting condition for compatible finite families; it does not mean injective preservation of all meets and joins. A \emph{very strong} homomorphism requires compatibility for all choices of preimages of a compatible family. Under the latter hypothesis, the concrete property is inherited by the image: quotient a Boolean completion of the source by the ideal generated by the kernel events and use compatibility to prove independence of representatives. Thus the earlier strong-surjectivity result does not imply all OMPs have faithful concrete representations.

\subsection{State additivity, signed states and comparative obstructions}
The rank criterion for finite state equations omits positivity. Bure\v sov\'a and Navara \cite[Ex.~3.2, Ex.~3.3, Prop.~3.4]{StatelessAugment} show that even finite OMPs and OMLs can meet the augmented-matrix rank condition yet have no state. Their explicit OMP example covers the atoms with three horizontal tests and all but one atom with four vertical tests. Summing the normalization equations gives $3=4+s(a)$ and requires $s(a)=-1$. The system is consistent over $\mathbb R$, so signed states exist. Their second example achieves the same obstruction in a lattice. Thus the rank condition is precisely a signed-state existence check for the corresponding linear system, not a test of positive-state feasibility. This provides a concrete source example complementing the Farkas criterion derived in the present survey.

For finite OMPs Rogalewicz \cite[Thms.~2.1--2.3]{RogMeasures} compares several forms of numerical separation of noncompatible pairs. The implications tested are generally irreversible, but three stronger conditions become equivalent for a finite carrier: near-extreme values attainable to arbitrary precision can be promoted to exact endpoint values by successive subsequence extraction on a finite set of events. The source uses countably additive probability measures in its general definition; the limit argument for finite OMPs is free of this extra issue. This is structurally analogous to the bounded-moment compactness argument, but the conclusions concern scalar state separation, not joint projection relations.

A relative additivity condition lies between order preservation and full state additivity. Pt\'ak and Weber \cite[Thms.~2.6,2.7]{PtakRelative} construct a lattice logic with any specified nontrivial Boolean center admitting no twice-center-relative additive state. They use Boolean powers of a stateless Greechie logic and show that such a state would imply a fully additive normalized state on a nonzero central component, hence on the stateless factor. They further construct a finite three-homogeneous logic and a three-atom Boolean subalgebra for which no two-valued once-relative state exists. The paper develops the necessary pasting gadgets explicitly. These statements delimit the extension of the centrally additive representation theorem: requiring more additivity or binary values is not automatic.

De Simone and Pt\'ak \cite[Thms.~2.1,2.5,2.6]{SimoneGroup} study coarse-grained concrete logics $\Delta_{n,l}$ on $nl$ points generated by cyclic intervals of length $l$. A measure with values in an abelian group extends uniquely to the whole power set when the values on $l-1$ selected singletons are prescribed. The construction recursively determines the next singleton by subtracting the previous $l-1$ values from the prescribed interval measure. For $n\ge3$, lattice-ordered abelian groups permit extension of a nonnegative group-valued measure to a nonnegative measure on the full power set, by choosing suitable initial values with the order operations. The semigroup variant fails for arbitrary initial data because subtraction can force a negative value. These are exact extension results for a specific concrete family, rather than a general extension theorem for nonconcrete OMPs.

On a $\sigma$-class closed under complements and countable disjoint unions, ordinary linearity of integration of arbitrary jointly summable measurable functions cannot be taken for granted. Navara and Pt\'ak \cite[Thms.~1,2]{NavaraTwo} prove a criterion for linearity of the integral of a pair with respect to a two-valued measure, relating it to concentration on the class generated by the relevant functions. Theorem~2 gives a sufficient condition when one function takes only finitely many values; the proof builds the required containment sets inductively over those values. This is a precise demonstration that non-Boolean event structures can support probability measures without inheriting every classical integration identity.

\subsection{Partition realizations and categorical observables}
Dvure\v censkij, Pulmannov\'a and Svozil \cite[Thm.~6.2, Prop.~7.4]{PartitionLogic} characterize prime quasi-orthoalgebras as partition logics. Evaluate each element at the prime ideals omitting it; primality gives injectivity and orthogonal decomposition into a set partition. Conversely point membership in a partition logic gives a family of prime ideals separating labels. They realize partition logics from automata by making the output of a test equal to the index of the cell containing the underlying state. The partial summability depends on common test partitions; mere set-theoretic disjointness outside a recognized test does not automatically suffice. Thus this result relates operational realizations of the appropriate class to OA structure, without making every OA a set-representable OMP.

Jen\v ca \cite[Thms.~2,3, Cor.~1]{JencaPresheaf} uses the category of elements of the presheaf of finite Boolean observables on an EA. Riesz decomposition is equivalent to amalgamation of spans of such observables: refine two summable decompositions of each outcome into a common grid and assemble the refinements of the entire test. The OA property is equivalent to existence of a coequalizing arrow for each parallel pair. In the reverse direction, duplicating a nonzero self-orthogonal event on two atoms of a finite Boolean observable yields two maps; coequalization identifies orthogonal Boolean atoms, so their common image is zero and the event must have been zero. Filteredness characterizes Boolean algebras. This provides an explicit categorical signature for distinguishing EAs and OAs. It is different from reconstruction by a mere poset of Boolean subalgebras, since the category of all observables remembers non-injective maps.

\subsection{Further multivalued operators}
For a finite-height OMP, Chajda and L\"anger \cite[Thm.~8]{ChajdaResid} define
\[
 a\odot b=\min U(a,b')\wedge b,\qquad
 a\to b=a'\vee\max L(a,b),
\]
where $U,L$ denote upper and lower cones and the results are sets. Under their existential order-like relation on subsets these operations form a residuated operator structure, by moving between minimal upper and maximal lower bounds using orthomodularity. Divisibility, idempotence and complement recovery hold in this setting. The implication is not the same formula as the earlier implication-poset construction, so one must not silently transfer the residuation property between them. In their tense logic \cite[Thm.~3.3]{ChajdaTense} set-valued operators formed from minimal upper bounds over past times and maximal lower bounds over future times satisfy a dynamic pair condition on a finite OMP. The proof uses monotonicity of the upper and lower cones and the time relation to verify the unit, monotonicity and composite inequalities. This is modal dynamics of truth values, not operator-algebraic Hamiltonian evolution.

Their further work \cite[Thm.~5.1]{ChajdaSkew} uses the wider class of skew orthomodular and strong skew orthomodular posets. It establishes adjointness for operators formed by iterating cones and taking extremal elements under the ascending chain condition and two explicit cone-inclusion assumptions. The proof replaces the desired operator inequalities by inclusions of cones and uses those assumptions in opposite directions. Neither arbitrary OMPs with no chain condition nor arbitrary orthoposets automatically inherit this result.

Finally Brunet \cite[Props.~13--16]{BrunetRep} represents bounded orthoposets as sums of Boolean representation systems, identifying different observations of the same event under the prescribed partial order. For OMPs one has the additional joint-view condition for comparable events, because two comparable events are compatible; a further condition reflects the existence of a Sasaki-type operation for lattices. This reconstruction by observation systems belongs alongside the Boolean-context pasting theorem but uses additional transition data rather than only the incidence order. It does not produce a Hilbert-space orthogonal-sum homomorphism of the original quantum logic.

\subsection{Vector states and the linear space of compatible observables}
Hamhalter and Pt\'ak \cite[Props.~3.2,3.3, Thm.~3.4]{HamhalterH} study Hilbert-space-valued states, additive on orthogonal pairs with pairwise orthogonal images on orthogonal events and unit-norm value at the unit. For a finite-dimensional real Hilbert space $H$ of dimension $n$, call a logic $H$-rich when every permitted probability partition among $n$ nonzero orthogonal events is realized by squared norms of one such state. Every concrete logic is $H$-rich: choose a point of each disjoint event, an orthonormal basis $e_i$ of $H$, and map a set $M$ to the sum of $\sqrt{\alpha_i}e_i$ over selected points lying in it. Theorem~3.4 characterizes $H$-rich logics exactly by extension of every $H$-valued state from any Boolean subalgebra. Necessity follows by extending the chosen finite Boolean model. For sufficiency, select an extension on every finite Boolean partition by $H$-richness and an orthogonal coordinate change matching the given vectors. Common refinements ensure finite-intersection compatibility; the finite-dimensional unit ball is compact and the pointwise state equations are closed, so compactness yields a single extension on the whole Boolean subalgebra. This is not an arbitrary projection-valued chart extension, since a single Hilbert-valued state records vectors rather than operators on the entire space.

A rigorous linear structure for actual observations is possible inside common compatible contexts. Pt\'ak \cite[Thms.~1.1--1.3]{PtakObs} considers observables from Borel sets of a separable Banach space to a countably orthocomplete logic. A countable family of jointly compatible observables can be represented as measurable functions of one common observable, with a uniform family of coordinate-extraction Borel maps. The proof uses the Loomis--Sikorski representation of their common Boolean $\sigma$-algebra, measurable lifting, and the Borel identification of the countable product of the value space with the value space in the nontrivial separable case. Addition and scalar multiplication then act on the measurable coordinate functions; a countable basis argument proves the resulting operation is independent of the chosen common observable. An exhaustive family of compatible bounded observables becomes a Banach space with the spectral supremum norm. The Cauchy argument passes to a single common observable for the sequence and obtains uniform convergence outside one event-null set. This construction is confined to jointly compatible families; it does not introduce a total linear structure on the set of all OMP elements or arbitrary pairs of observables.

\subsection{Continuity, nonatomicity and observable addition}
D'Aniello \cite[Theorem 3.9]{DAnielloNonatomic}, for a concrete orthomodular poset, considers nonatomic states, binary splitting trees, countable atomless Boolean subalgebras and strongly continuous states. A nonatomic state gives a splitting tree by recursively decomposing each positive event into two positive events; a tree is equivalent to the existence of a countable atomless Boolean subalgebra. Assigning dyadic weights to the tree, extending the state by the concrete-state extension theorem and using the original partitions yields a strongly continuous state on the poset. The tree does not force a nonatomic state, and a strongly continuous state does not force a tree. These are assertions about the stated continuity notions rather than countable additivity.

Habil \cite[Theorems 4.6--4.7]{HabilBJ} proves relative Brooks--Jewett results for functions on difference posets, including orthoalgebras. The subdifference poset must have weak subsequential interpolation; the functions must be $k$-triangular and exhaustive there, with the specified pointwise convergence. The limit is exhaustive iff the original sequence is uniformly exhaustive. For additive maps into a commutative uniform semigroup, a contradiction argument chooses a continuous pseudometric witnessing failure of uniform exhaustiveness, then applies the scalar triangular theorem. The result imports a classical measure convergence mechanism without supposing that each pair of elements has a meet.

Even a two-valued state on a concrete sigma-class need not give an additive expectation for summable, noncommensurable observables. Navara's further theorem \cite[p.~331]{NavaraAdd} assumes that the range of one measurable function is nowhere dense, the closure of the range of the second is not the whole real line, and at least one is bounded on one side. The sum must itself be measurable. The proof first equates additivity with concentration of the measure on the sigma-class generated by the two functions and their sum, then uses half-line cuts and the three range conditions to enforce concentration. This strengthens the earlier result for finitely-valued observables; it does not provide a general real linear space of observables on arbitrary OMPs.

\subsection{Observable extensions and semiobservables}
An observable extension theorem of Dvure\v{c}enskij \cite[Theorems 1, 4]{DvurecObs} starts with a separable sigma-orthomodular poset and a strongly compatible atomic map on generators of a Boolean sigma-algebra. The countable signed intersections vanishing in the domain must vanish in the image. Under these requirements the range generates an atomic complete Boolean subalgebra, and the Sikorski extension principle applies. Without strong compatibility one cannot simply use the same method: there may be no such Boolean carrier. This theorem is about extending a map to a sharp observable, not just assigning compatible numerical distributions.

In Pulmannov\'a's semiobservable formulation \cite[Propositions 1--3]{PulmSemi}, generalized measurements are families of bounded real observables indexed by outcome events, with nonnegative normalized expectations and countable additivity on measurable partitions under the paper's sum-logic hypotheses. Simple semiobservables whose component observables are indicator observables correspond bijectively to ordinary observables. The proof reconstructs each sharp event from its indicator and uses the fullness of the state family to obtain orthogonality and equality for partition sums. The semiobservable set is convex; bounded affine-function representation by observables yields representation of affine probability-valued maps by semiobservables and closure under bounded pointwise limits of expectations. This is an early example of productive passage from sharp order structure to convex measurement structure without asserting that every OMP has the required sum or affine representation property.

Czkwianianc \cite[Theorem 1]{CzkwJoint} studies a distinct joint-distribution notion (all linear combinations have their probability pushforwards). On a sum logic, a regular finite family of one-sided bounded observables with pure point spectra satisfies probabilistic commutation: the joint distributions, in states where they exist, can be reproduced by a compatible family. The proof selects positive coefficients linearly independent over the countable field generated by the spectral values, making the associated scalar combination distinguish the tuples of the product spectrum. Applying the coordinate functions to that single observable yields a compatible family with the prescribed joint distributions. This theorem concerns the stated discrete spectra and sum logic assumptions, and the conclusion is equality of distributions on appropriate states, not equality of the original observables.

\section{Moment methods: from states to full separation}
\label{sec:moments}

A finite event hypergraph $\mathcal H=(V,\mathcal E)$ specifies a partition of the unit for every edge. This does not require that the vertices denote distinct events, nor that the hypergraph be the complete block diagram of an OMP. The distinction between hypergraph feasibility and faithful partial-algebra representation is decisive in interpreting computational results.

\subsection{Classical, generalized probabilistic and quantum models}

A generalized probability model on $\mathcal H$ is a function $p:V\to[0,1]$ whose sum is one on each edge. A classical model is a convex combination of those probability models taking values in $\{0,1\}$. For a finite hypergraph these form polytopes, but generally the former polytope is larger than the latter. A quantum model has a nonzero Hilbert space representation by projections $P_v$ with $\sum_{v\in e}P_v=I$ for every edge, and a state $\rho$ with $p(v)=\operatorname{tr}(\rho P_v)$. These definitions, and the role of the Foulis--Randall product in encoding Bell scenarios, are developed in detail in Ac\'in--Fritz--Leverrier--Sainz \cite[Secs.~2--5]{AFLS}. In that framework the quantum set allows Hilbert spaces of arbitrary dimension. No order reflection of an entire event poset is required.

The Foulis--Randall product incorporates adaptive local measurements, not simply products of edges. In a two-party situation one party's measurement choice may be conditioned on the other party's outcome. Normalization of every such protocol gives the respective marginal independence conditions, by comparing a protocol that changes the measurement choice after just one outcome with the corresponding constant-choice protocol. Conversely, a non-signaling model satisfies these normalization equations by summing out the last party and removing the dependence of its setting on earlier outcomes. This is the basis of the analysis in \cite[Sec.~3]{AFLS}. It illustrates why composition of partial event systems and composition of probability models cannot be reduced to ordinary Cartesian products of their carriers.

\subsection{An all-orders moment hierarchy}

Let $\mathbb R\langle p_v:v\in V\rangle$ be the free unital real $*$-algebra with self-adjoint generators (word reversal is the involution). Impose the projection and partition relations
\[
 p_v^2-p_v=0,\qquad \sum_{v\in e}p_v-1=0,\qquad
 p_up_v=0\ (u\ne v,\ u,v\in e).
\]
The last equations follow in operator representations from the other two, but explicitly including them is convenient at finite truncation levels. For a prescribed $p:V\to[0,1]$, an order-$r$ moment system consists of the values of a symmetric linear functional $\ell_r$ through total word degree $2r$. Require that $\ell_r(1)=1$, $\ell_r(p_v)=p(v)$, that the Gram matrix
\[
 M_{u,w}=\ell_r(u^*w),\qquad |u|,|w|\le r
\]
is positive semidefinite, and that $\ell_r(fqg)=0$ for every defining relation $q$ and words $f,g$ with total degree within the cutoff. At level $r$, feasibility is a finite semidefinite problem, assuming the prescribed entries are rational/algebraic or otherwise effectively given.

Ac\'in, Fritz, Leverrier and Sainz \cite[Lemma 6.1.1, Def.~6.1.2, Prop.~6.2.1, Thm.~6.2.2]{AFLS} use an equivalent all-orders formulation in which relations are encoded as append-word matrix equations (the finite levels need not be identical to the above relation-complete truncation). They prove that the quantum set is the intersection of all levels of their hierarchy. For clarity, the compactness and representation mechanism for the relation-complete formulation can be written as follows.

\begin{proposition}[All-orders feasibility in the finite-signature setting]
For a finite hypergraph in which each vertex belongs to at least one edge, a prescribed real probability table is the vector-state table of an arbitrary-dimensional projection representation if and only if relation-complete moment systems with that probability table exist at every truncation degree.
\end{proposition}
\begin{proof}
A vector state gives the functional immediately. Conversely, for each word $w$ and generator $p_v$, whenever all needed degrees lie below the cutoff,
\[
 \ell_r(w^*p_vw)=\ell_r((p_vw)^*p_vw)\ge0,\qquad
 \ell_r(w^*w)-\ell_r(w^*p_vw)=
       \ell_r(((1-p_v)w)^*((1-p_v)w))\ge0 .
\]
Induction gives $0\le \ell_r(w^*w)\le1$ for $|w|\le r$; Cauchy--Schwarz bounds every entry of the length-$r$ Gram matrix by one. Each word of degree at most $2r$ splits into $u^*w$ with lengths at most $r$. A diagonal subsequence over the countable set of words therefore produces a limiting functional $\ell$ on all finite words, preserving every relation identity, normalization, positivity and prescribed first moment. 

Give the vector space of polynomials the semidefinite inner product $\langle f,g\rangle=\ell(f^*g)$. Its null subspace is linear by Cauchy--Schwarz, and left multiplication by $p_v$ descends to this quotient because the same inequality gives $\|p_vf\|_\ell\le\|f\|_\ell$. Complete the quotient to a Hilbert space. The bounded operators induced by these left multiplications are self-adjoint, idempotent and satisfy the defining relations: for a relation $q$, the vector induced by $qf$ has zero norm since $\ell(f^*q^*qf)=0$. The unit vector induced by $1$ represents the given probabilities. Complexifying the real representation yields a complex model if desired.
\end{proof}

The upper bound on word norms is what permits all finite levels to be combined without choosing a compatible extension at each step. This proof does not imply that a particular solution of one finite semidefinite problem extends to a solution at the next level. Nor does it give a stopping degree for deciding membership in the quantum set.

\subsection{Injectivity and order reflection require additional moments}

For a fixed finite nontrivial OMP $P$, replace the hypergraph presentation by the full finite diagram of designated orthosums and complements. A pair $a\ne b$ is separated when $P_a-P_b\ne0$. For an ordered pair $a\not\le b$, the relevant operator is $(I-P_b)P_a$, and the corresponding positive polynomial is
\[
 q_{a,b}=p_a(1-p_b)p_a.
\]
For order reflection one needs $q_{a,b}$ to remain nonzero, not merely $p_a-p_b$. In a real or complex Hilbert representation, its expectation in a vector $\xi$ is $\|(I-P_b)P_a\xi\|^2$. The positive polynomials corresponding to weak injectivity are $(p_a-p_b)^2$.

The same all-orders proof yields the following criterion: a finite OMP has an injective projection representation precisely when there is a common $\delta>0$ and feasible moment systems at every order (starting at order at least two) imposing $\ell_r((p_a-p_b)^2)\ge\delta$ for all distinct pairs. For order-reflecting representation use the conditions $\ell_r(q_{a,b})\ge\delta$ for all ordered nonorders, at the same cutoff requirement. Necessity takes one vector witness for every separation, forms a finite average of their states (or a vector state in a finite direct sum of copies of the representing space), and chooses the minimum positive gap. Sufficiency preserves these finitely many positive inequalities in the limiting functional. This is the separation principle investigated in Higuchi's earlier Problem~8 work \cite[Thm.~2.1]{Higuchi8}; the ordered-nonorder version is a direct application of the same argument and is not a solution of the general full-lattice embedding problem.

A uniform gap for every pair at a fixed source also should not be confused with a gap uniform over source size. Nor is ordinary nonzero weak feasibility sufficient. In the cited Problem~8 preprint the constructed family of order-$r$ moment examples has a scalar projection representation but no weak embedding at all, notwithstanding a fixed positive label gap at the chosen finite order. This refutes a universal constant moment depth for that faithful-embedding test. Stronger computable-depth or exact-size bounds involve separate quantifiers.

\subsection{A compactness perspective on topology}

The moment compactness argument relies on contractions, not on compactness of the underlying projection lattice. Wilce's compact OA theory \cite[Props.~3.9,3.11,3.14, Thms.~3.12,4.8]{WilceCompact} is a useful complementary result. Under compactness, the Mackey decomposition relation is a closed subset of the triple product. In a Boolean OA it is the graph of meet, hence compactness and Hausdorffness imply continuity of meet and then join. In a compact regular OA each block is a maximal pairwise compatible set and is closed, so blocks are compact Boolean algebras and the OA is atomic. If zero is isolated, the closed nonzero part has a finite cover by neighborhoods containing no orthogonal pair; an orthogonal family has at most one member in each neighborhood. Finite height follows, even without regularity. Stable order together with isolated zero yields clopen strata by minimum number of atomic summands and allows the topology to be reconstructed from the atoms via quotient maps of orthogonal sums. None of these structural compactness results imposes a finite moment cutoff for arbitrary noncompact projective representations. In particular, the finite-height condition does not entail a finite carrier, as finite-dimensional Hilbert projection lattices already show.

\subsection{Moment rank and hypergraph C*-algebras}
The moment methods have their historical matrix-certificate precursor in Navascu\'es, Pironio and Ac\'in \cite[Theorems 8, 10]{NPA}. Positive semidefinite matrices indexed by words, normalized and satisfying the appropriate algebraic equalities, characterize commuting-operator quantum behaviors when certificates exist at every order. Rank-loop stabilization is a separate finite-dimensional gate: the words at the larger order span no new vectors, so the generator action descends to a finite-dimensional Gram space. These are certificates in the specified measurement algebra, not arbitrary sufficient finite cutoffs for a prescribed event algebra.

Fritz's free hypergraph C*-algebra paper \cite[Theorems 2.3, 2.16, 2.19]{FritzHyper} identifies those algebras with finite colimits of finite-dimensional commutative C*-algebras, also with algebras arising from synchronous games. An algebraic quotient by the formal relations can be nonzero while its universal C*-algebra is zero; positivity and bounded *-representations supply information not encoded by formal consistency. In Section 3, residual finite dimensionality, the existence of a nonzero algebra without finite-dimensional representations, and the decision problem for tracial states are treated separately. Theorem 3.6 concerns existence of a trace, more restrictive than unrestricted state existence. Neither assertion is a decision theorem for preserving all poset order comparisons.

Slofstra \cite[Theorems 1.1--1.2 and Corollary 1.4]{SlofstraClosed} constructs a nonlocal game with a perfect strategy in the closure of finite-dimensional correlations but no perfect spatial strategy, and establishes associated undecidability conclusions. The mechanism is a group embedding with control of approximate representations using linear-plus-conjugacy presentations. This refinement of the earlier embedding approach shows why a moment limit should not silently be interpreted as a finite-dimensional or spatial representation. The conclusion is consistent with the all-orders commuting representation theorem and does not by itself solve finite OMP order-reflection.

\section{Composition and tensor products}
\subsection{Tensor products and local tests}
To compare event algebraic composition to Hilbert-space tensor composition, one must specify the class of morphisms. In the category of orthoalgebras the tensor is universal for bimorphisms (normalization at the two units and partial additivity in each argument). Foulis and Pt\'ak \cite[Theorems 2.4, 4.11]{FPtensor} establish the existence criterion and explicit construction when one factor is Boolean. Finite partitions in that factor coordinatize compatible sums with events in the other factor; suitable bimorphisms then factor through the prescribed tensor. This is not a universal proof that any two orthoalgebras admit a nontrivial tensor. In particular it does not produce arbitrary abstract analogues of diagonal Hilbert embeddings into a tensor or doubled event structure.

\subsection{No-cloning and the tensor product of event structures}
Miyadera and Imai \cite[Theorem 1]{MiyaderaClone} prove that an orthoalgebra with the tensor construction specified in their paper admits a cloning homomorphism $\phi:P\otimes P\to P$ with $\phi(p\otimes1)=p=\phi(1\otimes p)$ for all $p$ iff it is Boolean. For $p\perp q$, the image $\phi(p\otimes q)$ is below both $p,q$ by bimorphism expansion, hence zero. Conversely if this image is zero, the identities for the two marginals force $p$ and $q$ to be the images of orthogonal terms $p\otimes q'$ and $p'\otimes q$. In particular $\phi(p\otimes p)=p$. For pairwise orthogonal $x,y,z$, expansion of $\phi(1\otimes z)$ leaves only $\phi((x\oplus y)'\otimes z)$, which is orthogonal to $\phi((x\oplus y)\otimes1)=x\oplus y$. Thus $P$ is coherent. Every pair $p,q$ has a joint decomposition given by the images of the four component tensor terms, proving compatibility and hence Booleanity. Conversely in a Boolean algebra meet is a bimorphism and induces the required morphism. The argument characterizes a universal copying operation in this event-algebra setting rather than arbitrary state cloning operations; it uses the indicated tensor and morphism definitions. Quantum logical composition is constrained before selecting numerical state spaces.

\section{Measurement: sharp tests and operational representations}
For projection observables, a finite family $(p_a)_a$ of pairwise orthogonal projections with sum $1$ implements a sharp test. For distinct commuting test families, the products $p_a q_b$ are projections and their sum over pairs is $1$. In contrast, a weak algebra representation by projections records the available effects and partial sums but does not necessarily reflect all comparisons of the original events. A state on the abstract structure need not extend to a state on the generated operator algebra. These distinctions are essential when the event algebra is used to model measurement data.

\subsection{Sequential and unsharp measurement: scope of the event model}
The partial sum $p\oplus q$ of orthogonal projections is their algebraic sum.
It is not a sequential measurement operation. For a Hilbert-space state
$\rho$ and projection $p$, the unnormalized postmeasurement operator for an
affirmative result is $p\rho p$; the probability of subsequently obtaining
the affirmative outcome for a projection $q$ is
$\operatorname{Tr}(\rho pqp)$, not in general the value of an event
in the original algebra. If $pq=qp$, then $pqp=pq$ is a projection and the
joint sharp event belongs to their common Boolean algebra. Conversely,
$pqp$ can fail to be a projection when $p$ and $q$ do not commute. In the
real plane take $p$ to project on the first axis and $q$ onto the diagonal.
Then $pqp=p/2$, a nonsharp effect. Thus attempting to encode every sequential
measurement by a partial event algebra loses even this elementary effect.
The semiobservable representation of Pulmannov\'a \cite{PulmSemi} and
Harding's categorical dynamics \cite{HardingDyn} implement two different
ways to add operations beyond bare event addition, under their distinct
assumptions. The sequential effect-algebra theory should therefore not
be identified with the OMP theory.

\section{Quantum information applications and limits}
The no-cloning result above demonstrates an obstruction to universal copying of events that precedes the choice of state space. On the probabilistic side, compatible empirical marginals can fail to come from a single classical hidden-variable distribution, whereas feasible commuting-operator models may fail to have finite-dimensional or spatial realizations, as the moment hierarchy and game results established above demonstrate. Exact correlations, approximate correlations, and finite-dimensional realizability are therefore different information-theoretic constraints. The linear-programming test for a finite state polytope is sufficient only for abstract finitely additive scalar event weights (not necessarily classical hidden-variable distributions) and cannot supply a certificate of quantum computation or tensor-product representation. Conversely, game-algebra undecidability is relevant to the computability of some representation problems, not an unqualified undecidability theorem for every morphism signature in OMPs.

\subsection{Correlation tests and their exact semantics}
In a hypergraph test model, finite families of events may be arranged as
orthogonal measurements in different contexts, without requiring a joint
global assignment. The classical set is described by convex combinations
of deterministic assignments when such assignments exist. A quantum model
uses projections and a positive functional, and the relaxation defined only
by each context's normalization and compatibility of probabilities can
be strictly larger. Ac\'in, Fritz, Leverrier and Sainz \cite{AFLS} separate
these sets and their exclusivity-based relaxations. Nonlocal games give
a computational presentation of the corresponding correlation constraints,
and Slofstra's nonclosure result \cite{SlofstraClosed} shows why convergence
of approximate finite-dimensional correlations does not imply existence of
an exact spatial realization. The matrix-rank certificate of
Navascu\'es, Pironio and Ac\'in \cite{NPA} provides a different type of
finite-dimensional positive witness. The common lesson is that exact
operational correlation data, faithful reconstruction of the event poset,
and the dimension of a model are distinct targets. None of these results
implies a computational advantage merely from the failure of distributivity
of the input OMP, nor does the abstract OA no-cloning theorem on its own
constitute a computational complexity separation.

\section{Computability and exact scope of current representation theorems}\subsection{Hypergraph constraints}
Fritz \cite[Lemma 10 and Section 3]{Fritz} translates a finite binary linear system over $\mathbb Z_2$ into a finite hypergraph. Quantum solutions are assignments of commuting self-adjoint involutions within each row, with product prescribed by the row parity. The hypergraph relations assign a projection $P_v$ to each vertex and $\sum_{v\in e}P_v=I$ for each edge; a Hilbert space must be nonzero. The translation is effective and preserves solution spaces in the sense stated in Lemma 10. The source then derives undecidability of quantum hypergraph representation and of the specified quasi-identity problem for Hilbert quantum logic. These are results about general finite hypergraph constraints, with no distinctness or nonzero requirement for individual vertex labels. 
The corresponding universal unital $C^*$-algebra is generated by symbols $p_v=p_v^*=p_v^2$ with the edge partition relations. If the algebra is nonzero it has a unital faithful representation, but different named generators can have become equal in that algebra. Thus the reduction must be strengthened before it establishes undecidability of weak OMP embedding: one needs a computable passage to an actual OMP that realizes a faithful representation exactly when the original instance is satisfiable. For order-reflecting representation, each ordered nonorder must additionally survive. This is why the 2021 result has a direct bearing on, but does not directly answer, the historical Problem 8 formulation.

Sun's December 23, 2026 preprint \cite{Sun} gives more recent complexity results. We report the precise theorem statements of that preprint, which have not yet been independently refereed in this survey. Its Definition 1.1 distinguishes a projection model (possibly identifying elements), a weak embedding (injective such model), and a strong embedding of an OML (also preserving all lattice meets and joins). Order reflection is stated separately. Theorem 1.2 constructs a decidable isomorphism-closed class $\mathcal S_3$ of finite simple nonmodular OMLs of height three whose strong-embedding recognition is $\Pi^0_1$-complete. Each input admits a weak finite-dimensional embedding from separated scalar models; moreover the preprint asserts an order-reflecting weak embedding on $\ell^2(\mathbb N)$ preserving all operations except possibly one specified join and its dual meet. The theorem's hardness is therefore not a weak-embedding hardness statement on $\mathcal S_3$.

Theorem 1.3 gives distinct statements for weak OMP representations: general finite inputs have $\Pi^0_1$-hard recognition and a $\Sigma^0_2$ upper bound; on a specified decidable class $\mathcal D_3$ of height-three OMLs, model existence, weak embeddability and unit-separated weak embeddability coincide and are $\Pi^0_1$-complete. When the target can have some finite dimension, the same three recognition problems are asserted $\Sigma^0_1$-complete for finite OMP inputs, already on $\mathcal D_3$. Theorem 1.4 gives another special decidable class $\mathcal D_4$ of simple nonmodular height-four OMLs in which strong, weak and model existence are equivalent and $\Pi^0_1$-complete. That class-specific bound must not be generalized to all height-four OMLs. Theorem 1.5 asserts stronger size-dependent finite-test obstructions for any computable truncation function, in a class of height-four lattices having no projection model; the prescribed rational tracial moments retain a uniform gap $1/4$ and have local Boolean comparisons through specified degrees. This is not the same source family or the same moment modality as Higuchi's Thm.~3.1.

In contrast, the strong-embedding recognition theorem in Higuchi \cite[Sec.~6, Thm.~6.1]{Higuchi7} uses full lattice tables with all meet and join entries and a different decidable class $\mathcal D$ of finite simple nonmodular height-four OMLs, in which maximal orthogonal atom families have four elements and a state gives weight $1/4$ to each atom. It claims lightface $\Sigma^1_1$-completeness, unchanged by fixing either real or complex field and an infinite-dimensional Hilbert target. The integrated preprint distinguishes the earlier result \cite{HiguchiEarly} on non-recursive enumerability at height four from this strengthened analytic completeness theorem. The two authors' class-specific complexity statements differ in input restriction, quantifier hierarchy and preservation requirement; neither subsumes the other simply because the two heights are different. In particular, the weak OMP claim of Sun does not follow merely from the earlier strong full-table claim, nor does Sun's special $\Pi^0_1$ class refute a $\Sigma^1_1$-hardness statement on a different class.

\section{Faithful gluing of local operator models}
\label{sec:glue}
There are two entirely different gluing questions in this survey. Pasting Boolean algebras constructs the event structure itself. Gluing operator charts constructs a representation of a given structure, with a specified local chart. The universal algebra criterion of Section~\ref{sec:universal} characterizes whether some representation separates labels, but in a structured cover it is desirable to retain the exact interface maps and compare the model classes. We summarize Higuchi's published tree and cycle results \cite[Thms.~18.1,19.1]{Higuchi8}, together with a subsequent internally verified analysis of treewidth two \cite{FRT012}. The latter is not independently published.

\subsection{Transport relations and elimination}
Let $\Gamma$ be a finite simple undirected graph, with nonzero unital complex $C^*$-algebras $A_v$ at vertices and edge algebras $D_{uv}$ injected unitally into the two endpoint algebras. Fix faithful unital representations $\rho_v$ on a common nonzero Hilbert space $H$; write $G=U(H)$. For an oriented edge put
\[
 S_{uv}=\{t\in G:\rho_u(d)=t\rho_v(d)t^*
                     \text{ for every }d\in D_{uv}\}.
\]
Here the marked injections are implicit in the notation $\rho_u(d),\rho_v(d)$. Then $S_{vu}=S_{uv}^{-1}$ and a joint representation in the prescribed local unitary equivalence classes exists if and only if there are gauges $g_v\in G$ satisfying
\[
 g_u^{-1}g_v\in S_{uv}
 \quad(uv\in E(\Gamma)).
\]
Indeed, the modified representation at $v$ is $\operatorname{Ad}(g_v)\rho_v$. This gauge condition encodes simultaneous equality of operators, not just agreement on ranks or transition probabilities.

\begin{theorem}[Exact elimination rule, FRT-012]
Suppose the base graph has treewidth at most two. Eliminate vertices in a fill-in ordering with at most two remaining neighbors at each step. An isolated vertex adds no condition. For one neighbor $a$, require that $S_{av}$ be nonempty. For two neighbors $a,b$, replace their constraint by
\[
 S_{ab}\cap S_{av}S_{vb},
\]
interpreting a previously unconstrained pair as $S_{ab}=G$. Keep inverse relations on reversed edges and test for emptiness. The procedure succeeds exactly when the original joint model exists.
\end{theorem}
\begin{proof}
A width-two tree decomposition gives the stated ordering by deleting leaf vertices not shared with the parent bag; fill-in edges stay within the deleted vertex's bag. For a degree-two deletion, every solution gives $g_a^{-1}g_b=(g_a^{-1}g_v)(g_v^{-1}g_b)$ in the indicated product, and it already satisfies $S_{ab}$. Conversely any remaining solution admits a factorization $g_a^{-1}g_b=tu$ with $t\in S_{av},u\in S_{vb}$. Define $g_v=g_at$, giving $g_v^{-1}g_b=u$. One-neighbor and isolated cases use the same argument with arbitrary unused gauge. Inductively, the remaining solutions are exactly the coordinate projection of the preceding solutions and lift to full solutions.
\end{proof}
In particular a tree requires only nonempty edge constraints, and its exact endpoint relation is the ordered product on the unique path after discarding branches. A single cycle yields the intersection of the products along the two directed paths. The procedure instead keeps correlated choices across separators when there are multiple cycles. Changing reference coordinates conjugates the relations at each endpoint consistently and has no effect on feasibility.

The price of the abstraction is visible in the operations: set multiplication and intersection are exact and may not be replaced by closure. The linear number of elimination steps is not a polynomial-time algorithm for arbitrary sets of unitaries. In a fixed finite dimension with algebraic coefficients the whole system is expressible in real closed fields, including a strict inequality for an ordered nonorder, but even in that case an efficient decision procedure requires further analysis.

\subsection{Preserving all nonorders}
For two distinct vertices $u,v$, put
\[
 T_{uv}=\{g_u^{-1}g_v:\ (g_w)_w
                        \text{ is a full-graph solution}\}.
\]
An ordered comparison $P\not\le Q$ between marked projections from $A_u,A_v$ is possible exactly when $T_{uv}$ meets
\[
 N_{uv}(P,Q)=\{t:\rho_u(P)\not\le t\rho_v(Q)t^*\}.
\]
For feasible base diagrams, all other order comparisons are forced precisely when this intersection is empty. The whole-graph endpoint set is not in general a product over any single path. It can be obtained by augmenting the tree decomposition along a path between bags containing $u,v$, adding $u$ to each bag along that path. The new width is at most three, and the endpoints can be left until last. At each deletion, enforce \emph{all} relations involving the deleted variable together, then take their common existential projection. After fixing one surviving gauge to the identity, at most two relative group coordinates are stored. This is exact separator elimination rather than a collection of independent consistency checks.

For nonstable prescribed references add all nonorder relations to the constraint system before eliminating. Independent endpoint queries need not yield one simultaneous model with the fixed ranks. If each local reference is stable, meaning every nonempty finite direct sum of copies is unitarily equivalent to it, individual full-graph witnesses for the finitely many cross nonorders suffice simultaneously: take their direct sum, preserving all required edge equalities and retaining each nonorder in its own summand; stability puts the local representations back in the original classes. Together with the base feasibility condition and local order reflection this is necessary and sufficient.

As proved in \cite{FRT012}, for finitely many fixed algebras and arbitrary faithful local representations, one may choose stable reference classes from their suitably amplified universal GNS representations without loss of projection order or algebra relations. More precisely, for $\theta=\max(\aleph_0,\max_v|A_v|)$ take $\kappa=2^\theta$ repetitions of the cyclic GNS representation of every state of each algebra. Given any joint faithful model, the generated algebra has density at most $\theta$; its $\kappa$-amplified universal faithful representation, restricted to each local algebra, has the stipulated class. The proof uses the state extension theorem for unital $C^*$ inclusions and decompositions of representations into cyclic reducing spaces to obtain mutual reducing inclusions, followed by an intertwining Schr\"oder--Bernstein argument. Faithfulness of the joint representation of the generated algebra preserves and reflects $(I-Q)P=0$. This is a structural normalization, never an amplification preserving a prescribed finite rank.

Under the following precise additional conditions this applies to a finite OMP cover: the occurrences of each event label form a connected subgraph, every required orthosum and its value lie within a piece, each piece has a locally order-reflecting representation, and common labels have marked equalities. Connectedness propagates equality of represented labels, and the local equations preserve the complementary and orthosum diagram. All source orders are then preserved, because $a\le b$ in an OMP is expressed by a sum $b=a\oplus c$. Cross-nonorder constraints ensure order reflection and thus injectivity. This is not preservation of all joins of a full OML lattice table. The arbitrary OMP problem is still open in this structural form: the practical complexity of the exact separator relations, and arbitrary graph width with variable charts, are not resolved by the bounded-width theorem.

The internal FRT-012 report also constructs an actual Boolean-block theta diagram: the three simple cycles all admit separately order-reflecting models with the same prescribed chart ranks, yet no simultaneous representation with those ranks exists. The diagram itself admits a faithful Boolean representation with other ranks. This separates the false inference from independent cycle consistency from the true existence of an unrestricted representation. The example therefore supplies an obstruction to a proposed algorithm for fixed charts, not an example of a nonrepresentable abstract OMP.

\subsection{Projection-profile blindness at one edge}
Even with one edge, preserving only comparisons against the boundary projections can lose essential information. Higuchi's subsequent internal report \cite{FRT015} gives an exact quotient-diagonal characterization. Let $D$ be a nonzero unital $C^*$-algebra and $I,J$ proper closed two-sided ideals. Put
\[
 A_I=D\oplus D/I,\quad j_I(d)=(d,q_I(d)),\quad p_I=(0,1).
\]
Use the analogous definitions at $J$ and require equality of the two representations of $D$. Then the order $p_I\le 1-p_J$ holds in every faithful joint model if and only if $I+J=D$. Indeed, the two weak-* closed kernel ideals of the normal extensions of the quotient maps are generated by complementary central supports $1-z_I$ and $1-z_J$ in $D^{**}$. Their sum is the kernel support of $I+J$, giving $z_{I+J}=z_Iz_J$. A mediator projection $e$ in the bidual must satisfy exactly
\[
 z_I\le e\le 1-z_J .
\]
If $I+J=D$ this interval is nonempty. Every faithful joint representation extends normally to the bidual and identifies this mediator at both vertices, proving the order. If $I+J$ is proper, take a nonzero representation of $D/(I+J)$ and use it through the second coordinates $D/I$ and $D/J$. On this summand $p_I=1$ and $p_J'=0$, so the order fails. To obtain a faithful joint model, append the simultaneous faithful base model on the direct sum of faithful representations of $D,D/I,D/J$, using at each endpoint the first coordinate representation on the first summand, its own quotient on its quotient summand, and the other quotient of its first coordinate on the remaining summand.

For a genuine boundary projection $h\in D$ the nontrivial two comparisons in the first vertex are $p_I\le j_I(h)$ iff $1-h\in I$, and $j_I(h)\le1-p_I$ iff $h\in I$. Combined with the reverse trivial comparisons (requiring $h=0,1$) this records exactly the projection profile $I\cap\operatorname{Proj}(D)$. Let $I_{\rm pr}$ be the closed ideal generated by that profile. The exact criterion for loss of forced-order information between two such diagrams is therefore
\[
 I+J=D\quad\text{and}\quad I_{\rm pr}+J_{\rm pr}\ne D .
\]
Replacing $I,J$ by their projection-generated ideals keeps all the named tests but removes the forced order. Conversely a forced and nonforced pair sharing the same profiles has a common least-ideal pair, forcing this criterion. For $D=C(X)$ with connected compact $X$, the only projections are $0,1$; distinct points $x,y$ give comaximal vanishing ideals with identical proper-ideal projection profiles. With coincident points the ideals are no longer comaximal. This proves blindness already at one edge. The result is specific to quotient-diagonal chart models, and does not purport to classify arbitrary $C^*$-algebra inclusions. The lesson is that all-boundary-projection profiles, even if recorded faithfully, do not in general determine forced cross orders; support information in the bidual can be essential.

\subsection{State shadows and fixed algebras}
Problem 8 v0.9 \cite{Higuchi8} moves beyond abstract representability to multiple exact finite structures. In Theorem 8.1(i) the graph is cubic bipartite with large girth and the specified small-cut forest property. A boundedly generated subortholattice is contained in a full Hilbert-representable forest whose restriction of positive-operator states coincides exactly with the original restriction. In (ii), terminal effect assignments obtained by deleting sufficiently separated disjoint edges extend exactly when the two shore totals agree. The result concerns positive operator \emph{effects}, not necessarily faithful sharp projections. Theorems 18.1 and 19.1 instead use fixed local complex $C^*$-algebras, exact shared inclusions, and path or cycle transport. Hence neither family subsumes the other. The former supplies exact local state shadows; the latter controls faithful simultaneous operator models, and explicitly detects forced cross-orders. A general theory of arbitrary OMP presentations must bridge precisely these gaps, not simply reassert the existing graph results.
A fixed local chart requires faithful unital representations of prescribed algebras and boundary maps. This is distinct from the preceding numerical state and moment methods.
Higuchi's consolidated Problem 8 preprint \cite[Thm.~15.1]{Higuchi8} also gives local-to-global weak Hilbert embeddings under explicit Boolean cover and boundary hypotheses. Corollary 18.3 tests ordered cross-nonorders in the fixed-algebra tree case.

\section{Fixed-chart extensions in arbitrary dimension}
A significant part of the proposed fixed-chart extension problem can be reduced directly to a genericity criterion. We include its elementary proof. Let $H=A\oplus A^\perp$ be complex, with fixed $\rho(a)=P_A$. Let the new Boolean piece split $A$ into nonzero orthogonal subspaces of prescribed Hilbert dimensions $r_1,\ldots,r_k$ summing to $\dim A$ (with feasible rank and codimension data), and split $A^\perp$ similarly. For a labelled new Boolean event $x$ let $M_x$ denote its subspace, a sum of designated atoms. Write $U_x$ for the sum of coordinate shores in which at least one of its designated atoms occurs, and $L_x$ for the sum of shores in which every atom is designated. Then always $L_x\subseteq M_x\subseteq U_x$.
\begin{proposition}
Under these prescriptions, for each old projection subspace $Y$, the order $M_x\subseteq Y$ is forced for every choice of the two orthogonal partitions iff $U_x\subseteq Y$. The order $Y\subseteq M_x$ is forced iff $Y\subseteq L_x$. Moreover all the finitely many cross-nonorders that are individually not forced can be made true simultaneously, provided all imposed cross-orders are orbit-forced.
\end{proposition}
\begin{proof}
Let $G=U(A)\times U(A^\perp)$ act on reference partitions, in the norm topology. The orbit is all partitions with the given dimensions, by choosing unitaries between corresponding orthogonal summands. The closed span of the orbit of $M_x$ is $U_x$, since any nonzero subspace has unitary images spanning its shore. The intersection of all images is $L_x$, since images of a proper closed subspace have zero intersection on a shore. These formulas prove the two forced-order criteria.

For $M_x\subseteq Y$ the order locus is the closed zero set of $(I-P_Y)gP_{M_x}g^*$. If nonforced, choose a witness $g_1$ where this operator is nonzero. For arbitrary $g_0$, a bounded self-adjoint logarithm $T$ of $g_0^*g_1$ exists in each unitary factor by spectral functional calculus. Thus $g(t)=g_0e^{itT}$ joins $g_0$ and $g_1$. Choose a matrix coefficient of the displayed operator nonzero at $t=1$. It is real analytic on the real line and hence nonzero at points arbitrarily near $0$. The nonorder locus is open and dense. The reverse order uses $(I-gP_{M_x}g^*)P_Y$ and the identical argument. A finite intersection is nonempty; countably many such conditions also suffice by Baire's theorem since the norm-topology unitary group is complete. Required orders through the common interface hold throughout, but nonforced additional orders are not covered by this argument.
\end{proof}
For freely attached Boolean pieces with all cross-orders forced through the common interface, this proves the fixed-chart extension criterion in arbitrary Hilbert dimension and for any feasible prescribed ranks and codimensions. In finite dimension the finite enumeration of positive integer rank splits gives an exact decision procedure (with effective matrix input). In infinite dimension the result is structural rather than an algorithm for unpresented subspaces. Additional required nonforced cross-orders constrain the unitary orbit to a closed subset and the genericity proof no longer ensures that the open nonorder conditions meet that subset.

\subsection*{Comparison of established methods and remaining barriers}
\begin{center}\small
\begin{tabular}{p{.24\linewidth}p{.34\linewidth}p{.33\linewidth}}
\hline
Method & Established scope & Not established by that result\\\hline
Boolean blocks & Context reconstruction and finite Greechie classification within diagram class & All finite OMPs classified; faithful Hilbert embedding\\
Cut completion & Finch A/B criteria and polar splitting criteria & Universal complete OML embedding\\
Scalar states & Rational polytope feasibility and special extension theorems & Projection representation and order reflection\\
All-order moments & GNS representation with uniform separation gap & Uniform finite cutoff and tensor-spatial realizability for bipartite correlations\\
Fixed-chart transport & Exact width-two propagation; query width three & Variable charts and effective infinite input\\
Tensor and no-cloning & Boolean-factor tensor; copying characterization & General tensor existence and abstract doubling\\\hline
\end{tabular}
\end{center}
\section{Open research agenda: exact scope and proof obligations}
The preceding account distinguishes existence, injectivity, order reflection and strong preservation. The general historical representation questions should be quoted with their source definition and separately from recent stronger statements. Fixed-reference separator elimination is established internally at width two, and the ordered-nonorder query has width three. The general effective representation problem with arbitrary variable local charts still requires a method that preserves the actual parameter-dependent algebra relations and certifies all comparisons. The following structural problems are not assertions that unrestricted Hilbert embeddability is decidable.
\begin{problem}[Effective fixed-algebra transport]
For a specified effective class of infinite-dimensional unital $C^*$-algebras and inclusions, characterize the exact separator relations of the width-two transfer theorem as effectively testable sets. Determine whether feasibility and ordered-nonorder witness tests have an effective uniform procedure for that class. In contrast, fixed finite algebraic matrices admit real closed field quantifier elimination; the complexity of repeated exact elimination and its representation size is a separate problem.
\end{problem}

\begin{problem}[Prescribed incidence in fixed charts]
Let a finite OMP have a specified order-reflecting Hilbert projection model and let an attached finite Boolean chart meet it along a four-element interface. Fix feasible Hilbert dimensions of the new atoms. Characterize simultaneous realizability of prescribed cross-orders not forced by the interface, together with all specified cross-nonorders, on the original Hilbert space.
\end{problem}

The preceding genericity argument resolves the freely attached case without added incidences. When additional orders are required, it is necessary to understand the intersection of their closed unitary orbit loci and the nonorder loci relative to that intersection. A first step is an exact feasibility description for two distinct prescribed inclusions sharing a new labelled event; an effective classification in finite-dimensional algebraic input must improve on merely invoking real quantifier elimination. The infinite-dimensional problem is structural, not a claim of decidability for arbitrary unpresented subspaces. This extension would give a stronger local attachment operation, but not by itself a general Hilbert embedding theorem.

\begin{problem}[State-surjective orthoalgebra completion]
Which finite OA $A$ admit an injective partial-sum-preserving map into an OMP $P$ such that every state on $A$ extends? Study separately a map also reflecting defined sums.
\end{problem}

A state-surjective OMP completion would identify exactly when a partial test theory can be sharpened without losing probability assignments. Let $A$ be finite; let $P$ be a candidate finite OMP with injective morphism. State restriction is a linear map of rational polytopes. Its surjectivity can be checked by extending each vertex of the old state polytope; by convexity, extension of vertices implies extension of every point. However, this only tests an already supplied $P$. It does not construct one or bound its size.
The earliest obligation is to characterize the constraints that associating a previously nonsummable orthogonal triple imposes on the old state coordinates. The specific necessary inequality is $s(a)+s(b)+s(c)\le1$ for every original state whenever the triple will jointly sum in an OMP. If this fails for an OA state, its extension is impossible. A complete result must decide whether closing under all such inequalities and morphism constraints suffices. If the original state polytope is empty, surjectivity is vacuous and not meaningful for this research emphasis; require a nonempty state family. A positive answer would give a new completion theorem for this partial signature, not full OMP-to-Hilbert representability. 

\begin{problem}[Variable-chart obstruction theory]
For bounded-width finite OMP covers with shared Boolean subalgebras, can a finite complete obstruction calculus decide faithful representation when the local charts themselves are variable? Specify the algorithmic input as finite OMP tables and finite marked Boolean overlap maps; the unbounded-dimension target is part of the question.
\end{problem}

Fixed local $C^*$-algebra transport theorems cannot distinguish scenarios where the best local representation itself changes with surrounding constraints. A useful invariant must encode representable local diagrams together with labelled interface representations, not collapse their types to yes/no feasibility. The first obligation is a complete composition theorem for two variable chart families that characterizes all compatible boundary types and ordered nonorders. Next prove closure under a width-two decomposition. A negative result on one scalar/moment representation does not imply that no other finite invariant exists. 

\section{Conclusion}
Three different forms of information recur throughout the theory: the algebra of partial tests, the state and observable data, and the operator representation with its exact comparison relations. Reconstruction from Boolean subalgebras is strongest when the chosen categories of morphisms preserve the data needed for orientation and partial sums. Decomposition and topological OAs provide a substantial body of models that need not be Hilbertian or even admit states. Moment compactness and bounded-width elimination characterize different representation problems and have different effectivity boundaries. The classification of finite structures with faithful operator representations therefore demands precise preservation signatures and cannot be inferred from context incidence, scalar probabilities, or individually feasible cycles. The unresolved research obligations stated above concern structural mechanisms rather than simply new isolated examples.

\end{document}